\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\XeTeXgenerateactualtext
\fi
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.15in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[hidelinks,hyperfootnotes=false]{hyperref}
\hypersetup{
  pdftitle={Point norms of cubic hypersurfaces over function fields of p-adic curves},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={The degree-three case of the Kato-Kuzumaki norm conjecture}
}
\setlist[enumerate]{leftmargin=*,label=\textup{(\roman*)}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{example}[lemma]{Example}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\nr}{\mathrm{nr}}
\newcommand{\sm}{\mathrm{sm}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\Norm}{\mathrm{N}}
\newcommand{\resf}{\mathbb{F}_k}
\newcommand{\kh}{K_v^{\mathrm{h}}}
\newcommand{\lh}{L_P^{\mathrm{h}}}
\newcommand{\br}[2]{[#1,#2]}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\divi}{div}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\inv}{inv}

\title{Point norms of cubic hypersurfaces over function fields of $p$-adic curves}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\begingroup
\renewcommand{\thefootnote}{}
\maketitle
\endgroup

\begin{abstract}
We prove the cubic case of the Kato--Kuzumaki norm conjecture for
the function field $F$ of a smooth projective geometrically integral
curve over a finite extension of $\Q_p$. For every cubic form in at
least ten variables over $F$, the norms from finite extensions over
which the form has a nontrivial zero generate $F^\times$. The result
holds over every finite extension of $F$, includes singular cubics
and $p=3$, and requires no reduction hypothesis on a total space.
A count on filtered Riemann--Roch spaces controls the orders of
ratios of cubic values at vertical valuations. The main step in
patching local products of norms is to compare their individual
factors. We do this by passing from one product to the other along
a chain of exceptional curves obtained by blowing up closed points.
We also prove the norm assertion for diagonal forms of degree $d$
prime to $p$ in more than $d^2$ variables and for certain sums in
disjoint blocks, including a family of quartics in seventeen variables
at $p=2$. For smooth hypersurfaces in more variables than the square
of the degree we describe the prime-to-$p$ part of the kernel of
horizontal localization by means of cycles on an alteration.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The conjectures of Kato and Kuzumaki relate the cohomological
dimension of a field to the norm groups of hypersurfaces of small
degree. For ordinary field norms, the question is whether every
nonzero scalar is a product of norms from finite extensions over
which the hypersurface has a rational point. Over the function
fields considered here we prove this for every cubic form in at
least ten variables.

Throughout the paper $k$ is a finite extension of $\Q_p$, with ring
of integers $R$, uniformizer $\varpi$ and finite residue field $\resf$.
We fix a smooth projective geometrically integral curve $C/k$
and write $F=k(C)$ for its function field. For a scheme $X$ of
finite type over a field $L$, we put
\[
 \begin{aligned}
 N_1(X/L)&=\left\langle \Norm_{E/L}(E^\times)
                \mid [E:L]<\infty,\ X(E)\ne\varnothing\right\rangle,\\
 D(X/L)&=L^\times/N_1(X/L).
 \end{aligned}
\]
We call such an $E$ a \emph{point field}. Transitivity of norms
shows that the residue fields of closed points suffice. We write
$N(X)$ for the norm group when the ground field is clear.

For a hypersurface of degree $d$ over an infinite field, intersection
with a line not contained in the hypersurface gives a zero-cycle of
degree $d$. Taking norms of scalars along this cycle yields
\begin{equation}\label{eq:exponent}
                   L^{\times d}\subset N(X).
\end{equation}
Thus the quotient has exponent dividing the degree. The equality
$D(X/L)=0$ means that every element of $L^\times$ is a product of
norms from point fields, which may depend on the element.

In the notation of Kato and Kuzumaki \cite{KK}, the property $C_2^1$
requires this equality over every finite extension $L/F$ for every
hypersurface of degree $d$ in $\PP^n_L$ with $n\ge d^2$. In terms
of the number $b=n+1$ of variables, the condition is $b>d^2$.
Our first theorem settles the case of cubics.

\begin{theorem}\label{thm:cubic}
For every finite extension $L/F$ and every cubic form in $b\ge 10$
variables over $L$, the projective hypersurface $X$ it defines satisfies
\[
                         N_1(X/L)=L^\times .
\]
There is no smoothness or good reduction hypothesis. In particular
this includes residue characteristic three.
\end{theorem}

Our second theorem concerns weighted sums of forms in disjoint
sets of variables. We state it over $F$, but it applies equally
over any finite extension with its own field of constants.

\begin{theorem}\label{thm:blocks}
Let $d\ge 2$ and
\begin{equation}\label{eq:blocks}
 f=\sum_{i=1}^r a_i h_i(Z_i),\quad
 a_i\in F^\times,\quad 1\le b_i=\#Z_i\le d,\quad
 b=\sum_i b_i>d^2 .
\end{equation}
The $Z_i$ are disjoint, and the $h_i$ are forms of degree $d$ over
$R$. A singleton block is $Z_i^d$. For $b_i\ge2$ assume that
$\bar h_i$ defines a smooth projective hypersurface of degree $d$
over $\resf$. Then $N_1(\{f=0\}/F)=F^\times$ in each of the following
cases.
\begin{enumerate}
\item $p\nmid d$.
\item $d$ is a power of $p$, there are at most $d$ singleton blocks,
and for every $i$ with $b_i\ge2$ there exists $v_i\in\resf^{b_i}$
with $\nabla\bar h_i(v_i)\ne0$.
\end{enumerate}
\end{theorem}

In part~(i) all the blocks may be singletons. The dyadic example
in the following corollary illustrates how binary blocks provide
the nonzero derivatives required in part~(ii).

\begin{corollary}\label{cor:quartic}
Every diagonal form of degree $d$ prime to $p$ in more than $d^2$
variables has full point norm group. In particular this holds for all
diagonal quartics in at least seventeen variables when $p$ is odd.
When $p=2$ it holds, for example, for
\[
  \sum_{i=1}^8 a_i(X_i^4+X_i^3Y_i+Y_i^4)+a_9 Z^4
\]
with arbitrary nonzero weights in $F$. Each binary block may be
replaced by any integral lift of the same reduction.
\end{corollary}

\begin{proof}
A linear equation in at least two variables has a nontrivial rational
zero. In higher degree a zero diagonal coefficient gives a coordinate
point. For nonzero coefficients apply Theorem~\ref{thm:blocks}(i)
to singleton blocks. For the dyadic example use part~(ii).
In characteristic two the
two derivatives of the displayed binary form are $X^2Y$ and $X^3$.
Their only common projective zero is off the hypersurface, and the
$Y$-partial is nonzero at $(1,0)$.
\end{proof}

The full field of constants of a finite extension of $F$ is finite
over $k$. Normalization gives a smooth projective geometrically
integral curve over this new field of constants, and the hypotheses
on the blocks persist under extension of the constants. It therefore
suffices to prove both theorems over $F$.

\subsection{Earlier results and outline of the proofs}

Over $p$-adic fields, Kato and Kuzumaki \cite[\S\,3, Corollary~1]{KK}
proved the prime-degree case of $C_1^1$, and Wittenberg
\cite[Corollaire~5.5]{Wit} proved $C_1^1$ in every degree.
For the function field $F$, Izquierdo and Lucchini Arteche
\cite[Main Theorems A and B]{ILA} proved $C_2^2$. Under the additional
hypothesis that $C(k^{\nr})\ne\varnothing$, where $k^{\nr}$ is the
maximal unramified extension of $k$, they proved the equality
$N_2(Z/F)=K_2^M(F)$ for every hypersurface $Z\subset\PP_F^n$ of
degree $d\le n$. Both results concern Milnor $K_2$. Here the
norms take values in $K_1^M(F)=F^\times$.

On the components of the closed fibre of a model of $C$ we use
Izquierdo's construction of a linearly disjoint point field
\cite[proof of Theorem~1.4]{Izq}. His argument over global
function fields uses the separable parts of point fields. For a
hypersurface of degree $d\le n$ in $\PP^n$ over a global function
field of characteristic $p$, his Theorem~1.18 shows that the norm
quotient has $p$-power exponent. For cubics in characteristic three
this bound alone does not imply vanishing. We also need smooth
points over separable extensions to lift the norms, and control
of the individual norm coordinates to patch them.
In Section~\ref{sec:residue} we construct the local norms directly
and apply the weak approximation theorem of Demarche and Wei for
multinorm equations \cite[Theorem~1]{DW}.

The difficulty with patching already appears when two local
expressions for the same element involve different cubic fields.
The quotient of two norms can have order zero although each norm
has order prime to three. Multiplying either entry by a scalar
changes the order of its norm by a multiple of three. For the permutation
lattice of a disjoint union of two transitive sets of cardinality
three, the image of the invariants under augmentation is $3\Z$.
We therefore record the field and the element giving each norm.
On every branch without a linear factor we seek to make the
entries whose norms have order prime to three cancel in pairs.

At vertical valuations a count on filtered Riemann--Roch spaces
gives the required orders even for nondiscrete valuations, hence
local lists on a single model (Section~\ref{sec:valuation}).
Sections~\ref{sec:patch} and~\ref{sec:residue} handle the units once
each unmatched norm has order divisible by three. The key step is
Lemma~\ref{lem:triangle}. Along a chain of blowups one cubic value
changes its leading term. At the change its ratio with a fixed value
has order prime to three. We keep the same root in the same field
on both incident branches, so this coordinate cancels on each.
Section~\ref{sec:finish} assembles the local solutions. For blocks
we can match the roots directly by choosing common parameters
(Section~\ref{sec:weighted}). Both proofs resolve only the surface
modelling $C$.

Part~\ref{part:horizontal} studies the kernel of localization at
the closed points of $C$ for smooth hypersurfaces with $b>d^2$.
Theorems~\ref{thm:finite} and~\ref{thm:crossings} describe its
prime-to-$p$ part by cycles on an alteration and give a sufficient
vanishing criterion. The general quartic case and $C_2^1$ in all
degrees remain open here.

\part{Point norms for cubics and weighted blocks}\label{part:norms}

\section{Cubic values at vertical valuations}\label{sec:valuation}

Let $f$ be a cubic in $b$ variables with $X(F)=\varnothing$.
For \emph{all} nonzero $s,t\in F^b$ put $\rho(s,t)=f(s)/f(t)$.
For independent $s,t$ the cubic $f(s+Tt)$ has no root over $F$,
hence is irreducible. A root $\theta$ gives a point field and
Vi\`ete's formula gives
\begin{equation}\label{eq:negative}
                 \Norm_{F(\theta)/F}(-\theta)=\rho(s,t).
\end{equation}
Write $\br{s}{t}$ for the entry specifying this field and the
element $-\theta$. A minus sign means using its inverse. For
$s=ct$ record $c$ in a separate scalar coordinate on a fixed
cubic point field, since $\rho(s,t)=c^3$. A \emph{list} is a sum
of signed entries with repetitions and a scalar coordinate. Its
value is the product of their norms, with all scalars multiplied
in the reserved coordinate. Equal values alone never identify
entries. We cancel matching occurrences only with the specified
field and element in common.

\subsection{The filtration associated with an anisotropic cubic}

Over a henselian field the roots of an irreducible cubic have
the same valuation. The resulting bounds on the mixed coefficients
give a filtration on the space of variables. We write valuations
additively, with value group $\Gamma$, and regard $\tfrac13\Gamma$
as an ordered subgroup of the divisible hull.

\begin{lemma}\label{lem:filtration}
Let $f$ be a cubic form over a valued field $(L,v)$. Suppose $f$
remains anisotropic over the henselization at $v$. Put $q(0)=\infty$ and
$q(x)=v(f(x))/3$ otherwise. Then
\[
 q(ax)=v(a)+q(x),\qquad q(x+y)\ge\min\{q(x),q(y)\}.
\]
If $f(x+Ty)=\sum_{j=0}^3 c_j T^j$ for $x,y\ne0$, then
\begin{equation}\label{eq:coeff}
                  v(c_j)\ge(3-j)q(x)+j q(y).
\end{equation}
\end{lemma}

\begin{proof}
For independent vectors the cubic on the line is irreducible over
the henselization. Uniqueness of the extended valuation gives all
three roots the same value, counting multiplicities. Their product
has value $3q(x)-3q(y)$. Expansion in elementary symmetric functions
gives \eqref{eq:coeff}. For dependent vectors use the binomial
formula. Evaluate at $T=1$ to obtain the inequality. As for any
ultrametric norm, equality holds when the two values differ.
\end{proof}

Reduction on a graded piece uses the coefficient bound. Only the
field of scalars in the following decomposition needs a discrete
valuation.

\begin{lemma}\label{lem:graded}
Let $K\subset L$ be complete discretely valued for the restriction
of $v$, normalized by $v(K^\times)=\Z$. Let $U\subset L^b$ and
$W\subset L$ be finite dimensional $K$-spaces. Suppose all
coefficients of $f$ after substitution of a $K$-basis of $U$ belong
to $W$. Give $U$ the norm $q$ of Lemma~\ref{lem:filtration} and $W$
the valuation $v$. Both spaces have orthogonal bases. With
\[
 \begin{aligned}
 U_\alpha&=\{x\in U:q(x)\ge\alpha\}/\{x\in U:q(x)>\alpha\},\\
 W_\beta&=\{w\in W:v(w)\ge\beta\}/\{w\in W:v(w)>\beta\},
 \end{aligned}
\]
the sum of the dimensions of $U_\alpha$ over the residue field of
$K$, taken once per class modulo $\Z$, equals $\dim_K U$, and
the corresponding sum for $W$ equals $\dim_K W$. If the residue
field of $K$ is finite, then
\begin{equation}\label{eq:graded}
                         \dim U_\alpha\le 3\dim W_{3\alpha}.
\end{equation}
In particular, for $K=W=L$ and $U=L^b$ there are at most three
classes in $\tfrac13\Z/\Z$. Within each, rescale the basis to one
value $\alpha$ and divide the restriction of $f$ by an element of
value $3\alpha$. Its reduction is anisotropic, even over an infinite
residue field. For a completion of $F$ the basis can be taken in $F^b$.
\end{lemma}

\begin{proof}
Call a basis $(e_i)$ orthogonal for a norm $w$ if the value of a
linear combination is the minimum of $v(a_i)+w(e_i)$ over its
nonzero terms. Suppose a subspace already has such a basis and $x$
is outside it. For each approximant $y$ in the subspace consider
all $z$ there with $w(x-z)\ge w(x-y)$. This is the ball about $y$
of the indicated value, and these nonempty balls are nested. In the
given coordinates each is a product of closed balls, singletons or
whole copies of $K$. Indeed a lower cut on $\Z$ has a least allowed
integer unless every integer or no integer is allowed. Nested closed
balls in $K$ have nonempty intersection by discreteness and
completeness. Thus a best approximant $y_0$ exists. The vector
$x-y_0$ extends the orthogonal basis, since cancellation at an equal
value would improve $y_0$. This argument works with values of
arbitrary rank. The dimension formula follows by rescaling the basis
vectors in each value class with powers of a uniformizer of $K$.

Choose lifts $x_1,\ldots,x_t$ of a basis of $U_\alpha$ of value
$\alpha$. In $f(\sum X_i x_i)$ all coefficients have value at least
$3\alpha$. For the terms involving two indices use \eqref{eq:coeff}.
For three distinct indices $i,j,l$ the coefficient is
\[
  \sum_{I\subset\{i,j,l\}}(-1)^{3-|I|}
                      f\Bigl(\sum_{\nu\in I}x_\nu\Bigr).
\]
Every summand has the required value. This argument avoids division
by either two or three. The coefficients lie in $W$ and reduce to
$W_{3\alpha}$. Expressing the result in a residue basis gives
$\dim W_{3\alpha}$ cubic forms in $t$ variables. A nonzero tuple
lifts to a vector of value exactly $\alpha$, excluding any common
nontrivial zero. This proves the assertion for $K=W=L$ and, over
a finite residue field, gives \eqref{eq:graded} by Chevalley--Warning.
For a completion of $F$, density and continuity of $f$ allow each
basis vector to be perturbed into $F^b$ by a vector of strictly
larger value. Orthogonality persists since the error in any nonzero
linear combination has value above the original minimum.
\end{proof}

\subsection{The Riemann--Roch estimate at a vertical valuation}

A valuation $v$ of $F$ is \emph{vertical} if its valuation ring
induces $R$ on $k$. Here we identify $v(k^\times)$ with $\Z$.
We bound the number of variables if all cubic values have orders
in one coset of a proper subgroup containing $3\Gamma$.

\begin{proposition}\label{prop:vertical}
Suppose $b\ge10$ and $X$ has no point over the henselization of $F$
at a vertical valuation $v$. Then
\begin{equation}\label{eq:vertical}
   H:=3\Gamma+
       \left\langle v(\rho(s,t))\mid s,t\in F^b\setminus\{0\}\right\rangle
           =\Gamma,\qquad \Gamma=v(F^\times).
\end{equation}
\end{proposition}

\begin{proof}
All $v(f(s))$ lie in one coset $A$ of $H$. Choose effective divisors
$D,D_0$ on $C$, with $\deg D>0$ and $D_0$ bounding the poles of the
coefficients of $f$. Write $\cL(B)=H^0(C,\OO_C(B))$ as a space of
functions. For each positive integer $n$ apply Lemma~\ref{lem:graded}
over $k$ to
\[
              U=\cL(nD)^b,\qquad W=\cL(3nD+D_0).
\]
Every substituted coefficient belongs to $W$. Write $m_\delta$ for
the graded dimension of $W$ in class $\delta$ modulo $\Z$. Each
input class $\alpha$ contributes at most $3m_{3\alpha}$, where
representatives can be shifted by integral values.

Suppose $H$ is proper. If $\Z\not\subseteq H$, then
$\Z\cap H=3\Z$. Two occurring input representatives with the same
output class have $3\alpha-3\alpha'\in H\cap\Z$, since both tripled
values lie in $A$. Hence $\alpha=\alpha'\bmod\Z$ and
\[
                    b\dim_k\cL(nD)\le3\dim_k W .
\]
If $\Z\subset H$, each output class has at most three input classes
above it, since $3(\alpha-\alpha')\in\Z$. Only output classes in
$A$ contribute. Let $W_0$ be spanned by the elements of an
orthogonal basis of $W$ with values in $A$. Every nonzero vector of
$W_0$ has value in $A$. Fix $h\in F^\times$ with $v(h)\notin H$
independently of $n$. The translates $W_0,hW_0,h^2W_0$ have
disjoint value cosets, as the
nonzero class of $v(h)$ has order three. Their sum is direct and
lies in $\cL(3nD+D_0+2(h)_\infty)$. Thus
\[
 b\dim_k\cL(nD)\le9\dim_k W_0
               \le3\dim_k\cL(3nD+D_0+2(h)_\infty).
\]
Dividing by $n\deg D$ and using Riemann--Roch gives $b\le9$ in
both cases. This proves \eqref{eq:vertical}.
\end{proof}

Discreteness enters only in the orthogonal decomposition over the
field of constants. The argument thus applies to valuations of
rank two and to valuations with transcendence defect.

\subsection{Passing to a single model}\label{sec:descent}

A compatible family of centres need not define a divisorial
valuation. This is where we use the full range of
Proposition~\ref{prop:vertical}.

By a model $S$ we mean a regular projective flat $R$-surface with
generic fibre $C$ whose reduced special fibre has strict normal
crossings. We allow arbitrary component multiplicities. Such a
model is obtained by birational resolution of the excellent surface
\cite{Lip} followed by point blowups on the regular surface to
resolve the reduced boundary
\cite[Expos\'e~X, 3.3.3 and Remark~3.3.4(ii)]{IT}. These operations
preserve $F$. The alteration in Section~\ref{sec:alteration} will
serve a different purpose.

For a point $P$ of the special fibre we put
$\lh=\Frac(\OO_{S,P}^{\mathrm h})$. A point field $E/F$ has a
\emph{linear factor} over an extension $L/F$ if $E\otimes_F L$ has
a factor $L$, or equivalently if $E$ embeds in $L$ over $F$.

\smallskip
\noindent\emph{Pointed étale descent.}
The henselization is the filtered colimit of pointed étale
neighbourhoods, which we can take integral by regularity. Thus
finitely many fractions and relations descend to one such
neighbourhood over an affine open. A lift of its residue section
to a henselian domain containing the affine base ring preserves
nonzero denominators. Indeed after inverting the nonzero base
elements the source is a field finite over $F$, so the induced
map is injective. Uniqueness of pointed lifts gives compatibility
on passing to smaller neighbourhoods. In particular,
domination of centres gives compatible embeddings of henselian
fraction fields. At a generic point the neighbourhood and its
residue section spread over a nonempty open of the component by
finite presentation. At each closed point there the section lifts
over the henselization, giving the same finite data.

\begin{lemma}\label{lem:compact}
Fix $a\in F^\times$ and assume $b\ge10$. On some model, every closed
point $P$ of the special fibre satisfies at least one of the following
conditions.
\begin{enumerate}
\item A finite point field has a linear factor over $\lh$.
\item A list of value $r$ satisfies $a/r\in\OO_{S,P}^\times$.
\end{enumerate}
These alternatives persist under domination of models.
\end{lemma}

\begin{proof}
At a generic point the henselian fraction field is algebraic over
$F$. Point coordinates there generate a finite point field as in (i).
In their absence Proposition~\ref{prop:vertical} gives (ii).
Spread (i) by pointed étale descent, or (ii) by spreading $a/r$ and
its inverse. The embeddings above and pullback of units give
persistence under domination.

There are now finitely many bad closed points on each model. Models
are directed under domination by taking the closure of the graph and
resolving with boundary. If every bad set were nonempty, their product
would be compact for the finite discrete topologies. The compatibility
conditions on the centres have the finite intersection property by
domination. Take compatible bad centres. The directed union of their
local rings is a valuation ring of $F$, since a graph model for a
function with target $\PP^1_R$ decides membership of the function or
its inverse. Its valuation is vertical. Henselization commutes with
this filtered local union, by descent of the finite pointed étale
equations. A point over the henselian fraction field would therefore
give (i) at a finite stage. In its absence \eqref{eq:vertical} gives
a list with $a/r$ of value zero. Both $a/r$ and $r/a$ belong to a
common local ring in the union, giving (ii). This contradicts badness.
\end{proof}

\subsection{A constant point field for units}\label{sec:constant}

For the remaining units we shall use one constant extension at
all closed points. The construction works in arbitrary degree.

By definition, a $C_i$ field is one over which every
form of degree $d$ in more than $d^i$ variables has a nontrivial zero.

\begin{lemma}\label{lem:systems}
If a $C_1$ field $K$ has a finite extension of degree $l>1$, then
$h$ forms of degree $d$ in $B>hd$ variables have a common nontrivial
zero over $K$. The function field of a geometrically integral smooth
projective curve over $K$ is $C_2$.
\end{lemma}

\begin{proof}
Iterating a degree $l$ field norm form gives an anisotropic form of
degree $l^s$ in $l^s$ variables. Substitute $\lfloor l^s/h\rfloor$
copies of the given system in independent variables, filling any
remaining slots with zero. If the system had no nontrivial zero, this
would be an anisotropic form of degree $dl^s$ in
$B\lfloor l^s/h\rfloor>dl^s$ variables for $s$ large. For the curve,
substitute sections from $\cL(nD)$ as above. The
$\dim\cL(dnD+D_0)$ equations of degree $d$ in $b\dim\cL(nD)$
variables meet the system bound for large $n$ if $b>d^2$.
\end{proof}

\begin{lemma}\label{lem:unram}
If $b>d^2$, a degree $d$ hypersurface $X/F$ has a point over
$Fk'$ for a finite unramified extension $k'/k$. In the henselian or
completed local ring at every closed point of the special fibre,
every unit is a norm of a unit from the corresponding constant
étale algebra. More generally, over a henselian local ring, a
residue solution of a product norm equation on units of nonzero
finite étale algebras lifts to one for any prescribed unit with
that residue.
\end{lemma}

\begin{proof}
The maximal unramified extension $k^{\nr}$ is $C_1$ by Lang
\cite{Lang}. It has a ramified quadratic extension by Eisenstein's
criterion. Lemma~\ref{lem:systems} gives a point over $k^{\nr}(C)$
and its finitely many coordinates descend to $Fk'$ as asserted.
This choice of a constant point field also occurs in the proof of
\cite[Main Theorem A]{ILA}.
The norm on units has differential at one given by the trace.
Over the residue field this is onto by nondegeneracy of the étale
trace pairing, even in degrees divisible by $p$. Translation gives
smoothness at every unit, also for products. Henselian lifting
proves the general assertion. Tensoring the local ring with the
integers of $k'$ gives a finite étale algebra with residue a
product of finite fields, whose norm is onto.
\end{proof}

\section{Patching products of norms}\label{sec:patch}

Two local solutions of the same multinorm equation may differ
on a branch. Their quotient is a point of the kernel of the
product norm. We give a sufficient condition on these quotients
for the solutions to patch.

\subsection{Fields on the arithmetic surface}

We mark a finite set $\cP$ of closed points of the special fibre
containing the crossings and meeting every component. We denote by
$\cU$ the set of connected components $U$ of the complement in the
reduced special fibre. Each $U$ is affine and lies on a unique
component. We write $v$ for the component and now normalize its
order by $v(F^\times)=\Z$, so $v(\varpi)$ is its multiplicity.
The ring $R_U$ consists of functions in $F$ regular everywhere on
$U$. The point and open fields are
\[
 F_P=\Frac\widehat{\OO}_{S,P},\qquad
 F_U=\Frac\widehat R_U,
\]
where the second completion is $\varpi$-adic. We write $\kh$ for
the fraction field of the henselization at the generic point of
$v$, $K_v$ for its completion and $\kappa=\kappa(v)$ for its
residue field, a global function field.

For $P\in\cP$ on $v$, the branch field $K_{v,P}$ is the fraction
field of the completion of $(\widehat{\OO}_{S,P})_{\mathfrak p}$
at the prime $\mathfrak p$ of $v$. Regularity of the component
ensures that there is just one such branch. The branch field is
complete for the \emph{primary order} $v$. Its residue field is
$\kappa_z$, the completion of $\kappa$ at the place $z$ determined
by $P$. We call the order at $z$ the \emph{secondary order}.

The maps from $F_P,F_U$ to $K_{v,P}$ form the patching diagram.
By Harbater, Hartmann and Krashen
\cite[Notation~3.2, Proposition~3.3 and Corollary~3.4]{HHK15},
our choice of marked points satisfies the hypotheses of the patching
theorem of Harbater and Hartmann \cite[Theorem~6.4]{HH}. The
inverse limit of the fields in this diagram is $F$. Base change
gives an equivalence between finite-dimensional $F$-vector spaces
and systems of vector spaces at the vertices with isomorphisms on
the branches. Earlier applications to forms and algebras appear
in \cite{HHK09}.

\begin{lemma}\label{lem:spread}
A finite extension of $\kh$ carrying a point of $X$ occurs as a
factor of a finite global point field after base change to $\kh$.
The same holds over $\lh$. Finite algebraic data over $\kh$, including
such factor decompositions, elements, and identities between their
norms, can be used over $F_U$ after shrinking $U$. Their images in
each branch field agree with those from $\kh$.
\end{lemma}

\begin{proof}
Both henselian fraction fields are algebraic over $F$. Adjoin to $F$
a primitive element of the specified extension and the coordinates
of a point in it. The field so obtained is finite over $F$, and its
compositum with the henselian field is the desired extension. This
gives the factor because our fields upstairs have characteristic zero.
The argument for a linear factor also applies to a henselization
for a composite valuation.

Apply pointed étale descent from Section~\ref{sec:descent}
to the finitely many coefficients, including idempotents, norm
identities and inverses. Take étale equations $P_i$ at the chosen
point and a component parameter $x$. Lift the
coordinates of its residue section to a tuple $c$ in the
generic discrete valuation ring. There $P_i(c)/x$ is regular and
the required Jacobian determinant and inverted functions at $c$
are units. Shrink $U$ so that $x$ defines the component throughout,
the coefficients, $c$ and all $P_i(c)/x$ lie in $R_U$, and the
indicated units and their inverses lie there as well. Each condition
excludes only finitely many closed points. Thus $c$ gives a section
over $R_U/xR_U$. On this open $\varpi$ is a unit times a positive
power of $x$, so $\widehat R_U$ is also $x$-adically complete.
Lift by Hensel's lemma and pass to fractions by the injectivity
above. In each complete branch ring both lifts induce the chosen
section over $\kappa_z$, hence coincide by pointed uniqueness.
This preserves the residues of unramified factors. We put one on
all unused factors.
\end{proof}

\subsection{Factorization through quasi-trivial tori}

For a finite product $E_\bullet=\prod_i E_i$ of finite point fields of
$X/F$, possibly with repetitions, the product norm has kernel
\[
            T=\ker\bigl(\Res_{E_\bullet/F}\Gm
                         \xrightarrow{\ \Norm\ }\Gm\bigr).
\]
Over a splitting field the norm is the product of the
coordinates, so its kernel $T$ is a torus. At a given branch we
write $K=K_{v,P}$.

\begin{definition}\label{def:allow}
A change of a norm tuple over $K$ is \emph{allowable} if it is
multiplication by the image of a point of a quasi-trivial $K$-torus
under a homomorphism to $T_K$. A quasi-trivial torus is a product of
restrictions of scalars of $\Gm$ from finite separable extensions.
Products and inverses of allowable changes are allowable.
\end{definition}

Simultaneous factorization for a quasi-trivial torus follows
from vector-space patching. Here the auxiliary tori may vary
from branch to branch.

\begin{proposition}\label{prop:patch}
Suppose the equation $\Norm_{E_\bullet/F}(\xi)=a$ has a solution at each
vertex $F_P,F_U$ and that on each branch the ratio of the two tuples
is allowable. Then $a\in N_1(X/F)$.
\end{proposition}

\begin{proof}
We first construct a single quasi-trivial torus $V$ over $F$ and a
map $V\to T$ lifting all the indicated changes on branch points.
Choose a finite Galois splitting field $M/F$ for $T$ with group $G$
and put $L=X_*(T)$, the lattice of cocharacters. For each subgroup
$H\subset G$ choose a $\Z$-basis of $L^H$. For each vector $\lambda$
in this basis include in $V$ one factor $\Res_{M^H/F}\Gm$, mapping
to $T$ by the lattice map
\[
                   \Z[G/H]\longrightarrow L,\qquad
                       [gH]\longmapsto g\lambda .
\]
Take the product of these maps. For every $H$, every element of
$L^H$ has an $H$-fixed lift, by using the identity cosets for $H$.

Choose a factor of $M$ over $K$ and let $J\subset G$ be the image of
the absolute Galois group of $K$. A homomorphism from any
quasi-trivial $K$-torus into $T_K$ is given by a map from a
permutation lattice to $L$. On each orbit take one generator and let
$H\subset J$ be the image of its stabilizer. Its image in $L^H$
has an $H$-fixed lift as above. Translating defines the lift on the
orbit, even if the source has a larger splitting field. Thus the
branch ratio lifts to $V(K)$.

Simultaneous factorization for $V$ follows directly from vector-space
patching. For a factor $\Res_{E/F}\Gm$, take free rank-one modules
over $E\otimes_F F_P$ and $E\otimes_F F_U$ and glue over the branches
by the given entries of $(E\otimes_F K)^\times$. The equivalence of
categories descends the vector spaces, the $E$-action and its
identities. The global space has dimension $[E:F]$ over $F$, hence
dimension one over $E$. A choice of basis expresses every branch
entry as a quotient of vertex entries. Project these factorizations
to $T$ and divide the vertex solutions by the respective factors.
They now agree and still have norm $a$. The inverse limit applied to
their coordinates and inverses gives $\xi\in E_\bullet^\times$ with the
required norm.
\end{proof}

\begin{lemma}\label{lem:moves}
The following rules apply to field factors of $E_\bullet\otimes_F K$. They
also apply on any sublist, with all other coordinates fixed.
\begin{enumerate}
\item For two factors $A,B$, an element of $(A\otimes_K B)^\times$
may be transferred by taking its norm to $A$ on one coordinate and
its inverse norm to $B$ on the other. In particular isomorphic
factors may exchange an element.
\item If a linear factor is present, every norm-one change is
allowable. Between factors of equal degree one may move scalars with
opposite exponents. In particular, consider a tuple of total norm
order zero with cubic entries, a separate scalar on a cubic field
and any further entries already units. If each nonscalar cubic
entry has norm order in $3\Z$ and no linear factor occurs, one can
make all entries units by moving scalars to the separate coordinate.
\item For factors unramified over $K$, an integral norm-one tuple
whose residue is sufficiently close to the identity in the
$z$-adic topology is allowable.
\item If the simultaneous splitting field of the factors is cyclic
over $K$, every norm-one tuple is allowable.
\end{enumerate}
\end{lemma}

\begin{proof}
In (i) the source is quasi-trivial and the two norms to $K$ cancel
by transitivity. For isomorphic factors use the component of the
tensor product given by the chosen isomorphism and one on the other
components. In (ii) solve for the linear coordinate, making the
kernel itself quasi-trivial. The scalar operation comes from
$\Gm$. A cubic étale algebra that is not a field has a linear
factor. In a cubic field all three conjugates have the same
valuation by henselianity. Thus norm order $3i$ means that
division by a scalar of order $i$ leaves a unit. After moving
each such scalar to the reserved coordinate, the total order
forces that coordinate to be a unit too.

For (iii) the kernel extends to a torus over the valuation ring of
$K$. Map a permutation lattice onto its cocharacter lattice by
taking the orbits of generators under an unramified splitting
group. The kernel is free over $\Z$. This gives a
smooth surjection from an unramified quasi-trivial torus with torus
kernel, also over the valuation ring. On $\kappa_z$-points of the
reductions the image contains a neighbourhood of the identity by
the local implicit function theorem. Lift a preimage of the given
residue by smoothness, and lift the remaining principal tuple at
the identity by Hensel's lemma.

For (iv) suppose first the cyclic group has prime-power order. The
fields are nested up to isomorphism. Using (i), transfer each entry
to a smallest field by the norm to that field. The remaining entry
has norm one and is $u/\sigma(u)$ by Hilbert's Theorem~90, where
$\sigma$ generates the Galois group of the smallest field. This is
again a torus homomorphism from a quasi-trivial torus. For a general
cyclic group pass to the fixed field of each Sylow subgroup in turn.
The base changes split into lists to which the prime-power case
applies. Taking norms back preserves allowability, by restriction of
scalars followed by the torus norm. The resulting powers have
exponents the Sylow indices, whose greatest common divisor is one.
The split case is immediate.
\end{proof}

\section{Residue forms and units on the branches}\label{sec:residue}

The residue calculation has two uses. Smooth point fields give
unit norms on a component, and a ratio of residue values adjusts
the second order at a flag.

For a component $v$ we retain the notation $\kappa$, $z$, $\kh$ and
$K_{v,P}$ of Section~\ref{sec:patch}. In our setting the existence
of a point over $K_v$ is equivalent to the existence of a point over
$\kh$. Indeed, in characteristic zero the reduced scheme admits a
stratification by smooth locally closed subschemes. On the stratum
containing the point over the completion, we approximate its
coordinates in the dense henselian subfield and apply the implicit
function form of Hensel's lemma. Sufficiently close approximation
preserves the nonvanishing conditions defining the open chart.

For a form $g$ over $\kappa$ we denote by $G=\{g=0\}$ the associated
projective hypersurface. In order to lift points by Hensel's
lemma, we work with the smooth locus. For every place $z$ and
every finite separable extension $L/\kappa_z$ we require
\begin{equation}\label{eq:local}
 L^\times=\left\langle\Norm_{B/L}(B^\times)
        \mid B/L\text{ finite separable},\ G_{\sm}(B)\ne\varnothing
             \right\rangle .
\end{equation}

\subsection{The large residue cubic}

In this subsection $f$ is a cubic in $b\ge10$ variables and
$X(K_v)=\varnothing$. Of the at most three value classes in
Lemma~\ref{lem:graded}, one has dimension at least four, since
$b>3\cdot3$. Restricting to that class, scaling and reducing gives
a cubic $g$ anisotropic over $\kappa$. We may choose lifts of
a basis of this graded piece over $F$.

\begin{lemma}\label{lem:smooth}
The hypersurface $G$ is geometrically integral. Over a finite
separable extension $L/\kappa_z$, the existence of a nontrivial zero
of $g$ implies the existence of a smooth one. The latter implication
holds also over the completion of the maximal unramified extension
of $L$.
\end{lemma}

\begin{proof}
A reducible cubic over $\kappa$ has a linear factor. If an irreducible
cubic becomes reducible with distinct geometric factors, these must
be three conjugate linear factors. Indeed separable conjugacy
permutes the components transitively, and any inseparable
multiplicity is common to them. In the distinct case a linear form
over a separable cubic field cuts out one of them, and at most three
linear equations over $\kappa$ make that form vanish. This contradicts
anisotropy. In the geometrically nonreduced case an irreducible cubic
must be a geometric cube of a linear form in characteristic three.
It is then $\sum a_i X_i^3$ over $\kappa$. Since
$[\kappa:\kappa^3]=3$, four or more coefficients are dependent over
$\kappa^3$. This also gives a zero.

Let $y\ne0$ be a singular zero over one of the fields in the
statement. The two highest powers of $T$ vanish in
\[
                  g(x+Ty)=g(x)+T\,dg_x(y).
\]
If $dg_x(y)$ is not the zero polynomial in $x$, choose $x$ making
it nonzero and solve for $T$. The derivative in direction $y$ at
the solution is still nonzero. Otherwise $y$ lies in the extension
of the $\kappa$-linear subspace
\[
                 R_g=\{u:dg_x(u)\equiv0\text{ in }x\}.
\]
The restriction of $g$ to $R_g$ has zero differential. Outside
characteristic three it is zero, forcing $R_g=0$ by anisotropy. In
characteristic three it is a sum of cubes with coefficients linearly
independent over $\kappa^3$. A uniformizer $\tau\in\kappa$ at $z$
is a $3$-basis both of $\kappa$ and of $\kappa_z$, since its order
is one and the respective degrees over cubes are three. It remains
a $3$-basis after a finite separable extension. In the unramified
completion it is still a noncube. In a Laurent expansion in a
uniformizer of $L$ some nonzero term has exponent not divisible by
three, and extending the perfect coefficient field preserves that
term. The degree over cubes there is again three. Expressing the
coefficients in the basis $1,\tau,\tau^2$ now proves that the
independence persists. Thus $R_g$ cannot contain $y$.
\end{proof}

\begin{lemma}\label{lem:cubicres}
The large residue cubic satisfies \eqref{eq:local}. At every $z$
there are two nonzero values of $g$ on vectors over $\kappa$ whose
orders differ modulo three. Consequently there is a ratio
$\rho(s,t)$ over $F$ of primary order zero whose primary residue
has secondary order nonzero modulo three.
\end{lemma}

\begin{proof}
Fix any finite separable $L/\kappa_z$. If $g$ is isotropic over
$L$, a smooth $L$-point by Lemma~\ref{lem:smooth} gives the
identity norm in \eqref{eq:local}. In the anisotropic case
apply Lemma~\ref{lem:graded} over $L$ itself. Among at least four
basis vectors in at most three classes, two have the same class.
Rescale them to equal value and reduce the scaled binary restriction.
It is anisotropic over the finite residue field. On dehomogenizing
we get an irreducible cubic (neither endpoint vanishes), separable
even in characteristic three by perfectness. A simple root lifts
over the unramified cubic extension of $L$. Its nonzero directional
derivative gives a smooth point of $G$ after undoing the scalings.
The norm supplies all units by the trace calculation of
Lemma~\ref{lem:unram}, and all orders in $3\Z$.

At least two classes occur. A single class would give an
anisotropic cubic in at least four variables over a finite field,
contrary to Chevalley--Warning. Choose $x,y$ from different classes.
Preserving their orders, perturb them so that $dg_x(y)\ne0$.
Indeed $dg_x(y)$ is a nonzero polynomial by geometric integrality
(in characteristic three vanishing would give a geometric cube),
and products of open balls over $L$ are Zariski dense. The vectors
are independent, so $g(x+Ty)$ has no root in $L$. This irreducible
cubic has nonzero derivative and its roots give smooth points.
As in \eqref{eq:negative}, the negative root has norm $g(x)/g(y)$
of order prime to three. Together these norms give \eqref{eq:local}.

For the flag assertion take $L=\kappa_z$. In the isotropic case
choose a smooth zero $x$ and $y$ with $dg_x(y)\ne0$. For $T$ of
large order the order of $g(x+Ty)$ is that of $T\,dg_x(y)$, giving
consecutive orders. In either case approximate
the two vectors over $\kappa$ without changing the orders of their
nonzero values. Lift their coordinates to $F$ in the chosen primary
basis. The common scaling of the restricted cubic cancels in the
ratio, and its residue is the ratio just constructed.
\end{proof}

\subsection{Moving a unit off a ramified factor}

Now let $f$ have arbitrary degree $d$ and suppose $G$ is
geometrically integral, satisfies \eqref{eq:local} and comes from
an integral scaled restriction of $f$ at $v$. The substitution
and scaling can be taken over $F$ by density, since preserving
rank and the reductions of the coefficients are open conditions.
For any finite separable extension $m/\kappa$ over which $G$ has
a smooth point, the unramified lift of the extension to $\kh$
carries a point of $X$ by Hensel's lemma in the scaled variables.
By Lemma~\ref{lem:spread} we may realize the lift as a specified
factor of a global point field.

\begin{lemma}\label{lem:transfer}
Let $K=K_{v,P}$ and let $A$ be any field factor of a finite separable
$K$-algebra. Given $u\in\OO_A^\times$, one can choose finitely many
unramified lifts as above whose base changes $B_i$ to $K$ satisfy
\[
          u=\prod_i\Norm_{A\otimes_K B_i/A}(w_i)
\]
for units $w_i$ in the corresponding integral tensor algebras.
Consequently a unit entry on $A$ can be moved by allowable changes
onto the $B_i$, with only units on the receiving factors.
\end{lemma}

\begin{proof}
Let $M$ be the residue field of $A$, $M_s$ its maximal separable
subextension over $\kappa_z$ and $[M:M_s]=p^j$ with $j\ge0$.
A local field of characteristic $p$ has degree $p$ over its
$p$-th powers by Laurent expansion, so $M\subset M_s^{1/p^j}$ is
equality by degrees.
For a finite separable extension $B/M_s$ we have
\[
                   BM=B^{1/p^j},\qquad
 \bigl(\Norm_{BM/M}(w)\bigr)^{p^j}=\Norm_{B/M_s}(w^{p^j}).
\]
The field equality follows from separable and purely inseparable
linear disjointness and $[B:B^{p^j}]=p^j$. The norm formula is
functoriality for the $p^j$-power isomorphism of these extensions.
Apply \eqref{eq:local} over $M_s$ to $\bar u^{p^j}$ and transport
the factors back by this isomorphism. Select $BM$ in
$M\otimes_{\kappa_z}B$ via the chosen inclusion of $M_s$ in $B$,
putting one on the other factors. The point is smooth over $B$.
If the product for $\bar u^{p^j}=1$ is empty, take a factor with
entry one. Such fields exist by \eqref{eq:local} since $M_s^\times$
is nontrivial.

To realize each separable $B/\kappa_z$ approximate a separable
defining polynomial by one over $\kappa$.
Krasner's lemma and Hensel's lemma give a root in $B$ generating it
over $\kappa_z$. Over the corresponding finite extension of the
henselization of $\kappa$ at $z$, a smooth point of $G$ descends
from $B$ by density and henselian lifting. The approximating root
and the point coordinates generate a finite separable $m/\kappa$
inside $B$ with completion $B$ at the chosen place. Thus the
required factors occur in $m\otimes_\kappa\kappa_z$. Assign one on
unused factors.

The unramified lifts stay finite étale on tensoring with $\OO_A$.
By the trace calculation of Lemma~\ref{lem:unram}, the residue
solution lifts to an exact product of unit norms. Norms in the
other direction to the $B_i$ remain units since inverses too are
integral. Apply Lemma~\ref{lem:moves}(i) with inverse entries on $A$.
\end{proof}

\begin{remark}\label{rem:trace}
The distinction between the trace and the scalar power map matters
even for degree three. In $\Q_3$ the principal unit $4$ is not a
cube, as is seen modulo $9$. In $\F_3((t))$ the unit $1+t^N$ is
not a cube for $3\nmid N$, however large $N$ is. In particular
secondary closeness cannot justify extracting a primary cube root.
\end{remark}

\subsection{The unit equation on the component}\label{sec:approx}

A primary unit need not have a solution on the constant copy.
For instance an unramified cubic residue field extension permits
only secondary norm orders in $3\Z$. We separate the choice of
fields from the prescription of further \emph{given} solutions.

\begin{proposition}\label{prop:units}
Assume that the original hypersurface $X=\{f=0\}$ over $F$ has
degree $d$ in $b>d^2$ variables. Let $G$ be the reduction of an
integral scaled restriction of $f$ at $v$. Assume that $G$ is
geometrically integral and satisfies \eqref{eq:local}.
Fix $u\in\kh$ with $v(u)=0$ and a finite product $E_\bullet$
of global point fields of $X$. At finitely many places $z$ of
$\kappa$, corresponding to points $P$ on $v$, prescribe a tuple
of primary units on the field factors of $E_\bullet\otimes_F K_{v,P}$
with product norm $u$.

\begin{enumerate}
\item One can first enlarge $E_\bullet$ by finitely many global
point fields and fix unramified factors over $\kh$, including
every factor of a separate copy of $Fk'$ from Lemma~\ref{lem:unram}.
Their residue list admits local solutions for $\bar u$ everywhere
and includes a separable smooth point field $m_*$ of $G$ linearly
disjoint from the Galois closure of the compositum of the others.
\item With this list fixed, let any further finite set of places
and any exact primary unit solutions of norm $u$ there on the
separate constant copy be given. There is a tuple of units on the
fixed unramified factors over $\kh$ with product norm $u$ matching
all original and additional tuples up to allowable changes. Unused
entries are one. The further set may be empty.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Choice of fields.} Transfer the prescribed units by
Lemma~\ref{lem:transfer}, keeping the very same global copies of
the lifts for the branches and the component. Apply
Lemma~\ref{lem:unram} to the full $X$, since the restriction
defining $G$ may have fewer variables. Add the separate constant
copy and retain every factor of its reduction over $\kappa$.
Only the lift of each such factor needs to carry a point of $X$.
The residue factors are constant extensions of $\kappa$. At every
$z$ their completions are unramified and supply every secondary
unit. Hence $\bar u\in\kappa^\times$ has a local solution on the
residue list outside a finite set. At each remaining place of
nonzero order use \eqref{eq:local} and the descent in
Lemma~\ref{lem:transfer} to add fields providing a local solution.

Let $E/\kappa$ be the Galois closure of the compositum of the
residue fields chosen so far. There is a finite separable smooth
point field $m_*/\kappa$ linearly disjoint from $E$. Indeed, choose
a separating transcendence basis on the smooth locus and shrink to
a finite étale projection from a nonempty open of that locus onto
an open of affine space. Its source stays integral after extension
to $E$, by geometric integrality. The composite cover from this base
change to the original open of affine space is thus integral. Hilbert
irreducibility over the global function field $\kappa$
\cite[Appendix~A, Theorem~A.1]{Drinfeld} gives a rational
specialization with integral fibre for the composite in positive
dimension.
The intermediate fibre is $\Spec m_*$ and $m_*\otimes_\kappa E$
is a field. In dimension zero a smooth geometrically integral point
already has field $\kappa$.

Adjoin the lift of $m_*$ and fix this list with residue fields $m_i$.

\emph{Choice of tuple.} Take the additional solutions on the
constant copy, with ones elsewhere. The equation
\begin{equation}\label{eq:multinorm}
                  \prod_i\Norm_{m_i/\kappa}(\xi_i)=\bar u
\end{equation}
has solutions everywhere locally. Put $m_*$ alone on one side of
the partition and all previous fields on the other. Since
$m_*\cap E=\kappa$ with $E$ the Galois closure for the entire
second side, this meets the hypothesis of Demarche and Wei
\cite[Theorem~1]{DW}. Their theorem gives a global solution and
weak approximation for \eqref{eq:multinorm}. Choose the solution
sufficiently close to the finitely many prescribed residue tuples
for Lemma~\ref{lem:moves}(iii). Lift it to the unit equation over
the henselian valuation ring at $v$ by the smooth norm map. At
each prescribed branch the ratio is an integral norm-one tuple
with residue in the required neighbourhood. Lemma~\ref{lem:moves}(iii)
and the initial transfers give the conclusion.
\end{proof}

\section{Changing cubic norm expressions by blowups}\label{sec:change}

Fix $a\in F^\times$, $b\ge10$ and $X(F)=\varnothing$. Our aim is
to match individual entries of the point and component lists at
a branch whenever their norm orders obstruct a scalar correction.

\begin{proposition}\label{prop:match}
There is a model $S$ with a finite set $\cP$ as in
Section~\ref{sec:patch} and the following data.
\begin{enumerate}
\item Whenever $X(K_v)\ne\varnothing$, choose a point field with a
linear factor over $\kh$. Every other component has a list of
value $r_v$ with $v(a/r_v)=0$ and $a/r_v$ a local unit at every
unmarked point of $v$.
\item Each $P\in\cP$ has either a point field with a linear factor
over $\lh$, or a list of value $r_P$ with
$a/r_P\in\OO_{S,P}^\times$.
\item At each incidence $(v,P)$ there is a point field with a
linear factor over $K_{v,P}$, or the two lists satisfy the following
condition. Cancel all specified common terms, retaining their exact
field coordinates. The norm of every remaining entry
\emph{separately} has order divisible by three on $v$.
\end{enumerate}
\end{proposition}

\subsection{The two orders at a flag}

On the model of Lemma~\ref{lem:compact}, a $K_v$-point gives
a $\kh$-point by the smooth stratum argument in
Section~\ref{sec:residue}, hence a linear factor by
Lemma~\ref{lem:spread}. Otherwise use \eqref{eq:vertical}.
Mark the crossings, a point on each component and all exceptions
to the local unit condition or to spreading a linear factor.
Lemma~\ref{lem:compact} gives (ii).
A linear factor on either side implies (iii).

At any remaining incidence we choose regular parameters $x,t$
at $P$ such that $x$ defines $v$ and $t$ defines the second
component if there is one. The flag determines the valuation
\[
 e(H)=\left(\ord_x H,\
   \ord_P\bigl((Hx^{-\ord_x H})\bmod x\bigr)\right)
              \in\Z^2_{\mathrm{lex}}\qquad(H\in F^\times).
\]
The extension of this valuation to the branch field is henselian.
Indeed, both the field with its primary order and the residue field
with its secondary order are complete discretely valued fields.
If there is a point over the henselization for $e$, the field
generated by its coordinates gives a linear factor on the branch.
The same holds for the corresponding flag on the strict transform
after point blowups. We may thus restrict attention to the other
incidences.

Put $E_s=e(f(s))$ and $c_s=E_s\bmod3\in\F_3^2$ for $s\ne0$.
The label $\Delta\br{s}{u}=c_s-c_u$ is $e(\rho(s,u))\bmod3$,
extended additively to signed lists. Scalars contribute zero.
The point list has label $e(a)\bmod3$, whereas for the component
list only the first coordinate is prescribed. By
Lemma~\ref{lem:cubicres} we may append copies of an entry of
primary order zero and nonzero secondary order modulo three to
make the labels agree. A scalar monomial in $x,t$ corrects the
remaining exponent difference in $3\Z^2$ through its cube. This
augmentation is local to the flag. Against the unchanged generic
list the additional ratio has primary order zero.

\subsection{Relations in the plane of labels}

\begin{lemma}\label{lem:plane}
Given a finite set of vectors with labels $c_s\in\F_3^2$, use
signed entries $\br{s}{u}$ with $\Delta\br{s}{u}=c_s-c_u$,
allowing distinct choices for the same endpoints. Any two lists
of equal total label are connected, apart from scalar coordinates,
by the following operations.
\begin{enumerate}
\item Insert or delete a relation of total label zero whose entry
labels all lie in one fixed one-dimensional subspace of $\F_3^2$.
\item For noncollinear labels use the triangle relation
\begin{equation}\label{eq:triangle}
          \br{s}{u}\ \longleftrightarrow\
                         \br{s'}{u}+\br{s}{s'} .
\end{equation}
Either sign is permitted.
\end{enumerate}
\end{lemma}

\begin{proof}
In the free abelian group on the entries, (i) kills entries of
label zero and triples of any entry. Equal labels give equal classes,
and opposite labels give opposite classes. Each occupied direction
thus contributes at most one generator over $\F_3$. This handles
collinear labels, including a single label or none. Otherwise a
noncollinear triangle relates three directions by (ii), leaving
two generators with independent images. There are only four
directions. For an edge in the fourth, take a vertex of the first
triangle off its line. Both other sides of the resulting triangle
have old directions, so (ii) expresses the last generator too.
The label map on the quotient is therefore injective.

To implement a signed triangle relation without its input, insert
that entry and its inverse by (i) and change one occurrence by (ii).
Delete opposite copies by (i). Replacing an entry by one with the
same label but different coordinates uses only (i).
\end{proof}

\subsection{Regular subdivisions near the original component}

A primitive ray $w=(h,j)$ in the first quadrant gives the order
$w(E)=hE_1+jE_2$ on monomials. We order the rays by increasing
slope $j/h$, starting with $(1,0)$. At a node corresponding to
adjacent rays $w_1,w_2$ of determinant one, the exponents of a
monomial in the two local parameters are $w_1(E),w_2(E)$.
Blowing up this node inserts the ray $w_1+w_2$. Both assertions
follow by dividing one parameter by the other in the two charts
of the blowup, also in mixed characteristic. By the Euclidean
algorithm, any finite set of rational rays occurs in a regular
subdivision obtained in this way. The axis $t=0$ may be horizontal,
but every interior ray inserted gives a vertical divisor since its
centre lies over $P$.

For any direction in $\F_3^2$, the slopes of the primitive rays
annihilating it modulo three are dense among the positive slopes.
Indeed, in the open cone determined by any interval of positive
slopes there are integral vectors arbitrarily far from the origin
in a prescribed nonzero perpendicular residue class. Dividing the
coordinates by their greatest common divisor, which is prime to
three, gives the desired rays.
Thus we can impose finitely many such conditions in any prescribed
order, leaving room between successive rays.

The choice of interval is governed by a finite set of nonzero
rational functions $H$. On positive rays sufficiently close to
$(1,0)$, each $H$ is a monomial of exponent $e(H)$ times a unit.
This holds on the open parts of the exceptional curves and at the
intervening nodes, including the node on the original component.
Indeed, after removal of the $x$-power, a regular numerator has
the form
$t^m u+xr$ with $u$ a unit and $r$ regular. On a ray with $h>mj$
the term $xt^{-m}r$ vanishes along the divisor. At a node the
inequalities for the two rays give regularity there. The same
argument applies to denominators. On the open part of an exceptional
curve the unit remaining after removal of the original monomial
restricts to the constant given by the original unit at $P$.

Apply this observation to $a$, the fixed values $f(s)$, the
scalar entries and the nonzero mixed coefficients of all pairs
to be used in \eqref{eq:triangle}. Narrow the interval so that
each lexicographically positive difference in \eqref{eq:coeff}
for these pairs stays positive throughout it.
This is a finite choice, made \emph{before} the rays and the
monomials multiplying the moving vectors are chosen. For example, the
lexicographically positive difference
\[
         3(-2,-20)-2(-6,9)-(4,-6)=(2,-72)
\]
has value $-142$ on $(505,16)$ and positive value on $(1769,16)$.
An interval chosen from the endpoint labels alone could thus
be too large.

\subsection{Changing parallel terms}

Use the same list on each stretch between changes, including its
nodes. If the exponent of its value, including the scalar cube,
is $E\equiv e(a)\bmod3$, multiply the scalar by the monomial of
exponent $(e(a)-E)/3$. Then $a$ divided by the list value is a
unit throughout the stretch.

For operation (i) of Lemma~\ref{lem:plane} we insert a ray
annihilating the common direction. On the corresponding component
we retain the terms common to the neighbouring lists and adjust
a scalar cube to obtain the order of $a$. This is possible since
the difference is divisible by three and $w$ is primitive. Every
term absent on one side has order divisible by three on this
component. At the two end nodes we use the respective neighbouring
lists. On the open part of the component the transverse monomial
parameter is invertible, so equality of the orders along the
component suffices to make the quotient a unit there as well.

\subsection{Realizing a triangle on one subdivision}\label{sec:triangle}

No primitive ray kills two independent labels modulo three.
Instead we preserve one norm coordinate through a change of
leading term.

\begin{lemma}\label{lem:triangle}
At a flag where $f$ remains anisotropic over the henselization,
fix a change \eqref{eq:triangle} in either direction and with
either sign, the common entries and the finite coefficient data
above. Assume the initial list has total label $e(a)\bmod3$.
One can realize the change up to scalar corrections on a regular
subdivision with the three designated rays in any given open
subinterval of the chosen slopes. At every new incidence of the
change the lists satisfy Proposition~\ref{prop:match}(iii).
The quotient of $a$ by the list value is a unit at the nodes and
on the open components off finitely many marked points. At those
points there are point lists giving unit quotients and satisfying
the same comparison.
\end{lemma}

\begin{proof}
For the forward direction choose three rays of increasing slope
in the subinterval and complete to a regular subdivision, requiring
\[
 w_-(\Delta\br{s}{u})=0,\qquad w(\Delta\br{s}{s'})=0,\qquad
 w_+(\Delta\br{s'}{u})=0\quad\text{in }\F_3 .
\]
We write $w=(h,j)$. Since $c_s\ne c_{s'}$ and the kernel of $w$
modulo three is generated by $(j,-h)$, there exist
$\lambda\in\{1,2\}$ and $I\in\Z^2$ such that
\begin{equation}\label{eq:bend}
              E_{s'}+3I-E_s=\lambda(j,-h).
\end{equation}
Put $H=x^{I_1}t^{I_2}$ and $s_H=s+Hs'$. Since $s,s'$ have
distinct labels they are independent. The entry we shall keep is
$M=\br{s_H}{u}$, of value $\rho(s_H,u)$. To compute its orders,
let $a_i'$ be the coefficient of $T^i$ in $f(s+Ts')$. For $i=1,2$
with $a_i'\ne0$, \eqref{eq:coeff} at the flag gives
\[
           3e(a_i')>(3-i)E_s+iE_{s'}
                   \quad\text{in lexicographic order}.
\]
Indeed, equality would imply $c_s=c_{s'}$ in $\F_3^2$. These strict
inequalities persist on the chosen interval. Multiplication by
$H^i$ leaves the difference unchanged, since
\[
 3(e(a_i')+iI)-(3-i)E_s-i(E_{s'}+3I)
                   =3e(a_i')-(3-i)E_s-iE_{s'} .
\]
Thus the choice of $I$ does not require us to shrink the interval
further. On every ray in it the mixed terms have order strictly
greater than the smaller of the pure orders. By \eqref{eq:bend}
the leading exponent of $f(s_H)$ is $E_s$ left of $w$ and
$E_{s'}+3I$ to its right.

On $w$ the two orders agree, but the initial monomials differ by
a nonconstant power of the residual parameter. Indeed, $(j,-h)$
generates the kernel on the integral lattice and pairs to $\pm1$
with the adjacent rays. Since the original unit residues are
constant, the two pure terms cannot cancel identically. At either
adjacent node, after division by the smaller monomial on that
side, the other pure term vanishes, as do the mixed terms.
The smaller monomial thus gives a unit quotient at each node.
The order of $\rho(s_H,u)$ on $w$ is $w(E_s-E_u)\ne0\bmod3$,
since the kernel line of $w$ cannot contain two independent
differences. Thus $s_H,u$ cannot be proportional and no scalar
correction removes the order of $M$ modulo three.

Here are the changing entries, omitting scalar cubes. Zero denotes
the empty list.
\[
\begin{array}{cccc}
\toprule
 \text{ray}&\text{left node}&\text{component}&\text{right node}\\
\midrule
 w_-&\br{s}{u}&0&M\\
 w&M&M&M+\br{s}{s'}\\
 w_+&M+\br{s}{s'}&\br{s}{s'}&\br{s'}{u}+\br{s}{s'}\\
\bottomrule
\end{array}
\]
Repeat the common node list on each intervening stretch.
At $w_-$ both $\br{s}{u}$ and $M$ have norm order divisible by
three. At $w$ the \emph{same} $M$ cancels on both branches,
leaving only $\br{s}{s'}$ on the right, killed by $w$ modulo
three. The value of $M+\br{s}{s'}$ on that side has exponent
$E_s-E_u+3I$. At $w_+$ both $M$ and $\br{s'}{u}$ have norm
order divisible by three. Thus each stretch admits the two-coordinate
scalar correction above. On a designated component the discrepancy
in order is divisible by three, so primitivity gives a scalar
monomial correcting it. Away from the nodes it suffices that the
orders agree wherever the leading coefficient is a unit.

For the reverse change, $w_-$ now annihilates $c_{s'}-c_u$ and
$w_+$ annihilates $c_s-c_u$. The middle condition is unchanged.
We take the negative representative $\lambda\in\{-1,-2\}$ of the
required nonzero class in \eqref{eq:bend}, keeping $s_H=s+Hs'$.
On a ray $v'$ the order of the second pure term relative to the
first is $\lambda\det(v',w)$. Hence $Hs'$ dominates on the left
and $s$ on the right. The corresponding table is obtained by
reversing the order of the rows and interchanging the node columns.
The factor $\br{s}{s'}$ disappears at $w$, while $M$ remains on
the component and at both nodes. The stretch exponents now change
by $-3I$ instead of $3I$. The strict mixed bounds and the argument
at the two nodes use only the dominant side and $|\lambda|>0$.
Negating the changing entries realizes either change with negative
sign, reversing the order discrepancies.

Only on the open part of $w$ can the leading coefficient vanish,
at the finitely many zeros of the nonzero initial Laurent polynomial.
Mark each such point. Keep the component list, including $M$, and
append $\br{s}{s_H}$ at the point. Its norm has order zero on $w$,
and the exact identity of \emph{values}
\[
               \rho(s_H,u)\rho(s,s_H)=\rho(s,u)
\]
replaces the product by a monomial times a unit. All other factors
have this form and the orders on $w$ balance, so the quotient is a
local unit even at a multiple zero. For the negative sign use both
inverse entries. This correction keeps the specified coordinate
on the branch in either orientation.
\end{proof}

\begin{example}\label{ex:triangle}
Take $E_s=(0,0)$, $E_{s'}=(1,0)$ and $E_u=(0,1)$. For $N$ large
one may take
\[
          w_-=(12N+1,3),\quad w=(3N,1),\quad w_+=(3N-2,1),
          \quad H=t^{-N}.
\]
The relative exponent $(1,-3N)$ has orders $3N+1,0,-2$ on these
three rays. The old edge, the compensating edge and the final edge
have respective orders $-3,-3N,3N-3$ on their designated rays. The
moving term has order $-1$ on $w$. A scalar correction cannot remove
that order. It disappears from the comparison because the same
element of the same cubic field occurs in both lists.
\end{example}

\subsection{Matching the lists on a common model}

\begin{proof}[Proof of Proposition~\ref{prop:match}]
For each flag needing a change use Lemma~\ref{lem:plane} on the
endpoints of the augmented component and point lists. Fix the
interval for all their coefficients, then assign disjoint ordered
subintervals to the parallel changes and to the applications of
Lemma~\ref{lem:triangle}. Include all designated rays in one regular
subdivision. Auxiliary rays carry the stretch lists. At the original
end only the extra entries of primary order zero and scalars may
differ from the generic list. Resume the point list after the last
change, or use it directly if no change is needed. Its unit
quotient pulls back everywhere over $P$.

Use one global coordinate per specified cubic field and element,
raising the element to its total signed multiplicity at each vertex.
Thus common occurrences cancel before testing the remaining orders,
even around cycles of the incidence graph. For separate copies of
an identical field first transfer matching entries by
Lemma~\ref{lem:moves}(i) on that branch. Keep the scalar coordinate
separate throughout.

At a crossing of original components use disjoint intervals at the
two ends of the same quadrant, interchanging the parameters at the
other end. In the middle pull back the point expression. An end
where the flag henselization supplies a point needs no change.
On the strict transform the valuation and closed place are unchanged,
so that henselization still embeds into the branch field. If the
point expression itself uses a linear factor, its pointed data pull
back to all centres above $P$. At a smooth point the far end,
including any intersection with an auxiliary horizontal divisor,
is likewise covered by the pullback of the point expression.

Mark the new crossings and all exceptional zeros from
Lemma~\ref{lem:triangle}. The unit calculations give (i) off these
points, and the node and corrected point lists give (ii) and (iii).
Unaffected points keep their original data. Finally, on every new
component with $X(K_v)\ne\varnothing$ choose a linear factor over
$\kh$ as at the start. It is linear on every incident branch.
All choices involved only finitely many centres.
\end{proof}

\section{Patching the cubic norms}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:cubic}]
An $F$-point suffices. Otherwise fix $a\in F^\times$ and take
Proposition~\ref{prop:match}. We distinguish the branches by the
stage at which they are marked.

\emph{Original marks.} At $P$ place $a$ on a given linear factor,
or take the point list and represent the remaining local unit on
the constant algebra of Lemma~\ref{lem:unram}. This solves the
equation over $F_P$. On components with a linear factor put $a$
on it over $\kh$. At any branch with a linear factor comparison
is automatic by Lemma~\ref{lem:moves}(ii).

On each other component $X(K_v)=\varnothing$. Keep the component
list of value $r_v$ and put $u=a/r_v$. At each original branch
without a linear factor divide the point tuple by this list,
cancelling identical entries first. Proposition~\ref{prop:match}(iii)
and the cubic case of Lemma~\ref{lem:moves}(ii) give a tuple of
primary units of norm $u$ up to allowable changes. The constant
entries were already units. Since $b\ge10>3^2$, the large residue
cubic of Lemmas~\ref{lem:smooth} and~\ref{lem:cubicres} allows us
to apply Proposition~\ref{prop:units}(i) with these prescriptions.

\emph{Ramification.} With the residue list fixed, mark all its
ramification places, including those of $m_*$, before approximation.
Each new point lies on just one component. Use its identical list
and solve for $u$ on the reserved constant copy over $F_P$ by
Lemma~\ref{lem:unram}, since $u$ is a local-ring unit there by
Proposition~\ref{prop:match}(i). These are exact additional
solutions on the fixed fields. Proposition~\ref{prop:units}(ii)
now supplies the unit tuple over $\kh$. Multiply by the component
list to obtain all required comparisons at the current marks.

\emph{Spreading.} Shrink $U$ by Lemma~\ref{lem:spread}. At further
removed points repeat the point solution just given. Only the
selected unramified lifts and the constant copy can differ. Their
residue factors are unramified over $\kappa_z$, hence split over a
common cyclic unramified extension because the final residue field
is finite. Its unramified lift splits this sublist over the branch.
Apply Lemma~\ref{lem:moves}(iv) to the sublist alone, with no
secondary approximation. On a component using a linear factor
pull back the alternative given by Lemma~\ref{lem:compact} and
solve at the point as for the original marks. The branch has
automatic comparison.

Form the finite product $E_\bullet$ of the global point fields
used, including the linear witnesses on individual branches.
Extend every tuple by one on unused factors.
Proposition~\ref{prop:patch} gives $a\in N_1(X/F)$.
The discussion after Corollary~\ref{cor:quartic} gives the same
conclusion over every finite extension.
\end{proof}

\section{Weighted blocks and quartics}\label{sec:weighted}

We can match radical extensions directly by using the same local
equation for a component at all its marked points. Assume either
case of Theorem~\ref{thm:blocks}. Call a block of size at least
two \emph{active}. After reduction the weights may be arbitrary
nonzero elements of the indicated field. Scaling a block by $t$
multiplies its weight by $t^d$.

\subsection{Smooth zeros and norms of the reduced forms}

\begin{lemma}\label{lem:subcollection}
Take any subcollection of the reduced blocks in
\eqref{eq:blocks} of total size $m\ge d+1$.
\begin{enumerate}
\item Over every finite extension of $\resf$, each weighted sum
of these blocks has a smooth projective zero.
\item Over every extension of $\resf$, each such sum defines a
geometrically integral hypersurface.
\item Over a global function field $\kappa$ containing $\resf$,
each such sum satisfies \eqref{eq:local}.
\end{enumerate}
\end{lemma}

\begin{lemma}\label{lem:globalblocks}
Over $\kappa$ the full reduced sum in $b>d^2$ variables, with
arbitrary nonzero weights, has a smooth zero.
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{lem:subcollection} and~\ref{lem:globalblocks}]
\emph{Smooth zeros.} Use $K$ finite over $\resf$ with more than $d$
variables, or $K=\kappa$ with more than $d^2$. For $p\nmid d$ the
gradient of each block vanishes only at the origin over any
extension, by Euler's formula and smooth reduction, or by direct
differentiation for a singleton. The sum is smooth. Use
Chevalley--Warning over a finite field and the $C_2$ property from
Lemma~\ref{lem:systems} over the global field with its full finite
constant field.

For $d$ a power of $p$ put $s=[K:K^d]$, equal to $1$ in the finite
case and $d$ in the global case. Indeed for a rational subfield
$K_0$ of finite index with full constants,
$[K^d:K_0^d]=[K:K_0]$ and $[K_0:K_0^d]=d$.
More than $sd$ variables require
at least $s+1$ blocks, at least $s$ active since singletons account
for at most $d$ variables. Select $s+1$ blocks with at most one
singleton. In each selected active block take a vector with nonzero
gradient. A zero value gives a smooth zero. Otherwise, using $1$
in any selected singleton, the weighted values are dependent over
$K^d$. Write the coefficients of a nontrivial relation as $t_i^d$.
It must involve an active block, since one nonzero value cannot
support it. Scaling by $t_i$ and setting the other blocks to zero
gives a zero. In a participating active block the gradient has
been multiplied by a nonzero weight times $t_i^{d-1}$, proving
both smooth point assertions.

\emph{Geometric integrality.} Work over an algebraic closure.
For $p\nmid d$, smoothness and $m\ge3$ suffice by the projective
dimension theorem. In the power-of-$p$ case an active block occurs.
In the presence of a singleton,
divide by its weight and view the polynomial as $T^d-c$ over the
rational function field of the other variables. A nonzero partial
derivative in an active block shows that $c$ is not a $p$-th power.
The purely inseparable polynomial is irreducible, and its leading
coefficient is one. Now suppose every block is active. The projective
critical locus of each block is disjoint from its hypersurface.
It is therefore finite or empty, since a positive dimensional
projective subvariety meets every hypersurface of positive degree.
The affine gradient-zero locus is contained in a finite union of
lines through zero, with the form nonzero on each punctured critical
line, together with the origin. If there are $r'$ blocks, on each
product of critical lines and origins the equation of the sum cuts
the dimension by one unless the product is the origin. Thus the
affine singular locus has dimension at most $r'-1$. Here
\[
                       r'-1\le\lfloor m/2\rfloor-1<m-2.
\]
A repeated factor or the intersection of two different factors
would give dimension at least $m-2$. This proves (ii).

\emph{Local norms.} Fix $L/\kappa_z$ finite separable, with
uniformizer $\tau$. An active block alone gives a smooth zero
over a finite unramified extension. Its unweighted equation is
constant and smooth and has a point over a finite extension of the
finite constant field. If all blocks are singletons, then $p\nmid d$.
Since $m>d$, two weights have congruent orders modulo $d$. Scale
these variables to give both weights order $a$ and divide by
$\tau^a$. In the binary reduction $A T^d+B$ both coefficients are
nonzero, so a root over a finite residue extension is simple.
It lifts to a smooth point over the corresponding unramified
extension. In both cases the finite residue norm and the lifting
assertion of Lemma~\ref{lem:unram} give all units.

For order one take a root $\beta$ of $T^d+\tau T+\tau$. This
Eisenstein polynomial is separable even when $p\mid d$ since its
derivative has nonzero constant term. Over $L(\beta)$ all weights
have orders divisible by $d$. Scale by powers of $\beta$ to make
them units and lift a smooth residue zero by (i). Total ramification
gives norm order one for $\beta$, proving \eqref{eq:local}.
\end{proof}

\subsection{Matching the parameter extensions}

\begin{proof}[Proof of Theorem~\ref{thm:blocks}]
Fix $a\in F^\times$. Resolve on the arithmetic surface the union
of the special fibre and the supports of the divisors of $a$ and
all $a_i$. Mark all crossings of this union on the special fibre,
and at least one point of each component. For each component $v$
choose $b_v\in F^\times$ defining it at \emph{all} its marked
points. Such a finite set lies in an affine open. Indeed, a section
of a sufficiently high power of a relatively ample invertible sheaf
can be prescribed to be nonzero at these points by Serre vanishing,
and its nonvanishing locus is affine over the affine base. The
invertible ideal of the component becomes free over the semilocal
ring at this set. Take a generator.

At a marked point $P$ take regular parameters $x,y$ using these
chosen equations for the vertical components. If only one component
occurs, use for $y$ the other divisor of the support through $P$
when present, and otherwise any complementary parameter. Write
\begin{equation}\label{eq:monweights}
          a=x^i y^j u,\qquad a_s=x^{r_s} y^{t_s}u_s ,
          \qquad u,u_s\in\OO_{S,P}^\times .
\end{equation}
The exponents may be negative. For either ordering of the
parameters, put $\epsilon=(-1)^{d-1}$ and $\alpha_x^d=\epsilon x$.
The polynomial $T^d-\epsilon x$ is Eisenstein at $x$ over $F_P$,
so the extension has degree $d$ and $\Norm(\alpha_x)=x$.

This extension carries a point. Write $t_s=dq_s+t'_s$ with
$0\le t'_s<d$, and scale block $s$ by
$\alpha_x^{-r_s}y^{-q_s}$. Its weight becomes
$\epsilon^{-r_s} y^{t'_s}u_s$. Some group of equal $t'_s$ has total
size at least $d+1$, since the sum of the sizes exceeds $d^2$.
Set other blocks equal to zero and divide out the common $y$-power.
All remaining weights are units already in $\OO_{S,P}$. By
Lemma~\ref{lem:subcollection}(i) there is a smooth zero on reduction
at $P$. Correct one coordinate in the henselization, then undo the
scalings in $\lh(\alpha_x)$. The other ordering uses
$\alpha_y^d=\epsilon y$. Take $\alpha_x^i,\alpha_y^j$ for the
powers in \eqref{eq:monweights} and use Lemma~\ref{lem:unram} for
$u$. Descend each named root together with the point coordinates
by Lemma~\ref{lem:spread}. The factor over $F_P$ is the root
field since it contains the root and all coordinates lie there.

Over $\kh$ take $\alpha_v^d=\epsilon b_v$. The same Eisenstein
argument applies. Write $a_s=b_v^{v(a_s)}u_{s,v}$ and scale the
blocks by $\alpha_v^{-v(a_s)}$. All weights now have order zero.
Lemma~\ref{lem:globalblocks} and henselian lifting give a point.
Descend with the named root and use $\alpha_v^{v(a)}$ for the
order of $a$. At each marked branch
on $v$ the corresponding point-patch equation and the component
equation for the root are identical, by the semilocal choice of
$b_v$. They are still Eisenstein there. Match the named roots by
the resulting isomorphism and use Lemma~\ref{lem:moves}(i) to
cancel the entries, even if they were descended on different global
copies. The root of the other parameter has order zero on every
factor, and so do the constant entries.

For the remaining unit $a/b_v^{v(a)}$ group the original weights
by $v(a_s)\bmod d$. Choose a group of total size at least $d+1$,
equalize its orders by powers of $b_v$ on the blocks and divide
by the common power. Lemma~\ref{lem:subcollection}(ii),(iii)
gives the residue hypotheses in Proposition~\ref{prop:units}.
Apply both parts with the bound $b>d^2$ for the full sum and
the unit tuples just obtained, with no further prescriptions.
A linear factor on the component can also be used throughout.

Spread by Lemma~\ref{lem:spread}. At every newly removed point
the weights are powers of one local parameter times units. Group
the exponents modulo $d$ and rescale by that parameter. After
division by the common power the group of size at least $d+1$
has unit weights. A smooth residue zero by
Lemma~\ref{lem:subcollection}(i) lifts over $\lh$. Descend the
linear factor and put $a$ on it at the point. Comparison is
automatic, including at any newly marked ramification place.
Proposition~\ref{prop:patch} completes the proof.
\end{proof}

\subsection{Limits of the two arguments}\label{sec:limits}

The filtration used for cubics can fail even for a binary quartic.
An example over $\Q_3$ is
\[
                    f(X,Y)=(X^2+3Y^2)(3X^2+Y^2).
\]
Both factors are anisotropic since $-3$ has odd order. The values
at $(1,0)$ and $(0,1)$ have order one, whereas $f(1,1)=16$.
Thus $v(f)/4$ fails to satisfy the ultrametric inequality. This
example lies below the bound on the number of variables. Even if
one had such a filtration, the numerical estimate would present a
further difficulty. A proper subgroup containing $4\Gamma$ can have
index two. With four lifts per output class, a factor of four from
Chevalley--Warning and only two disjoint translates, the section
count would yield
$b\le4\cdot4\cdot4/2=32$ in place of the required $16$.

For a general mixed form, equalizing the orders of the pure powers
does not control all the mixed terms. At $p=2$ the reduction of a
sum of singleton fourth powers has zero gradient. The active blocks
in Theorem~\ref{thm:blocks}(ii) supply both a nonzero derivative and
a dependence over fourth powers involving a block with such a
derivative. In particular, the case of fully diagonal quartics in
seventeen variables over dyadic function fields remains open here.

An unrestricted quartic theorem would also have a consequence
for the index over the constant field. If a quartic $X_0$ in this
range over a finite extension $k_0$ of $k$ had index $h>1$, then
$t$ could not belong to the point norm group of $X_0$ over
$k_0(t)$. Indeed, at every place above $t=0$ in a point field,
properness gives a point of $X_0$ over the residue field. The
residue degree is therefore divisible by $h$. The formula for the
order of a norm shows that every product of point norms has order
divisible by $h$ at the origin. The absence of a rational point
alone would not give this obstruction.

\clearpage
\part{Horizontal localization for smooth hypersurfaces}\label{part:horizontal}

\section{Horizontal localization and zero-cycles}\label{sec:horizontal}

We now localize at the closed points of $C$. From
Part~\ref{part:norms} we use only Lemma~\ref{lem:systems},
together with the scalar inclusion \eqref{eq:exponent} of the
introduction. Throughout this part $X\subset\PP_F^n$ is smooth of
degree $d\ge2$, with $n\ge d^2$. We choose a smooth projective
geometrically integral $k$-variety $Y$ and a projective morphism
$\pi:Y\to C$ with generic fibre $X$. Projective closure followed
by resolution in characteristic zero gives such a $Y$. Although
$Y$ is smooth over $k$, the fibres of $\pi$ may be singular. For each
closed point $P\in C$ we write $h_P=\ind(Y_P)$ for the greatest
common divisor of the degrees over $k(P)$ of closed points of
the fibre. In this section we write $F_P^{\mathrm{hor}}$ for the
completion of $F$ at $P$ to distinguish it from the fields at
closed points of an arithmetic surface.

The subgroup $V\subset\CH_0(Y)$ generated by the images of cycles
of degree zero over $k(P)$ in the individual fibres $Y_P$ lies in
the kernel of pushforward. We put
\begin{equation}\label{eq:AJB}
  A=\CH_0(Y)/V,\quad J=\pi_*\CH_0(Y)\subset\Pic(C),\quad
  B=\ker(A\to J).
\end{equation}
Divisors identify $B$ with a kernel modulo constants. We then
remove the constants and compute the local quotients by the $h_P$.

\subsection{Fibre indices and principal divisors}

On free zero-cycles the image of pushforward is precisely
$\cD=\bigoplus_{P\in C^{(1)}}h_P\Z[P]\subset\operatorname{Div}(C)$.
Indeed, the degrees of the closed points of each fibre generate
the corresponding summand of $\cD$, and the kernel consists of sums
of degree-zero cycles within the fibres. Rational equivalences on
$Y$ map onto $\divi N_1(X/F)$. A vertical curve contributes zero,
while on the normalization of a dominant integral curve the
pushforward of a principal divisor is the divisor of the field
norm. Conversely, each closed point of $X$ has such a curve as its
closure. It follows that
\begin{equation}\label{eq:divisors}
 A=\cD/\divi N_1(X/F),\qquad
 B=\frac{\cD\cap\divi F^\times}{\divi N_1(X/F)} .
\end{equation}
In particular $dB=0$ by \eqref{eq:exponent}. Taking the divisor of a
function gives the exact sequence
\begin{equation}\label{eq:horizontal}
 0\to B\longrightarrow
 \frac{F^\times}{k^\times N_1(X/F)}
 \longrightarrow \bigoplus_{P\in C^{(1)}}\Z/h_P\Z
 \longrightarrow \Pic(C)/J\to0 .
\end{equation}
The last map sends a divisor to its class modulo the image of
pushforward.

\subsection{Norms of constants}

A failure of the norm assertion for constants would give a character
of prime order. To retain it while acquiring the $C_1$ property,
we prove the following auxiliary result. For context, Kartas
\cite[Theorem~1.2.2 and \S\S\,4.2--4.3]{Kartas} uses compactness
and existential closedness, and Gambardella and Kartas
\cite[Theorem~4.5, Step~3]{GK} use the special fibre Euler
characteristic to control the index in the pro-$\ell$ case.
We give the argument independently, using graph closures of a
support of minimal dimension.

\begin{lemma}\label{lem:characterfield}
Let $k_0$ be a $p$-adic field and $\chi$ a nonzero continuous
character of its absolute Galois group of prime order $\ell$.
There is an algebraic extension $L/k_0$ inside a fixed algebraic
closure with $\chi|_{\Gal(\overline k_0/L)}\ne0$, with absolute
Galois group $\Z_\ell$, and with the $C_1$ property.
\end{lemma}

\begin{proof}
Choose $\sigma$ on which $\chi$ is nonzero and whose image in the
$\Z_\ell$-factor of the absolute residue group $\widehat{\Z}$ is
nonzero. This is possible because the residue projection is an
open surjection and the nonzero locus of $\chi$ is open. The
pro-$\ell$ factor of the procyclic closure of $\langle\sigma\rangle$
maps injectively to $\Z_\ell$ with nonzero image and retains a
nonzero character. Let $L$ be its fixed field. The extended valuation
on $L$ is henselian and its absolute inertia is trivial. Thus all
finite extensions of $L$ are unramified. Adjoining roots shows that
its value group is divisible. Its residue field $u$ is an infinite
algebraic extension of a finite field with absolute group $\Z_\ell$.
Indeed the image of this factor in the residue group has infinite
index in $\widehat{\Z}$. In particular $L$ is a tame valued field.

\smallskip
\noindent\emph{The index over $u$.}
For every nonempty projective $u$-scheme $T$ the index divides
$\chi(T,\OO_T)$, where here $\chi(T,-)$ denotes Euler characteristic.
More generally it divides the Euler characteristic of every coherent
sheaf. We use the argument with supports and fields of constants
of Wittenberg \cite[Proposition~3.3 and Corollaire~3.5]{Wit},
here over an infinite algebraic extension of a finite field.
Filter coherent classes by the dimension of their support.
The successive quotients are generated by structure sheaves of
integral supports, as follows by taking generic lengths. For an
integral support $T_0$, normalization changes the structure sheaf
class only on smaller supports. The normalization over its full
constant field $u_0$ is geometrically integral, since $u$ is perfect.
It has a $u_0$-point by Lang--Weil \cite{LW}. Indeed a geometrically
integral model descends to a finite subfield and $u_0$ contains
extensions of that subfield of unbounded size. The index of $T$
therefore divides $[u_0:u]$, which divides the Euler characteristic
of the normalization over $u$. Induction proves the claim.

\smallskip
\noindent\emph{Compatible centres.}
Let $T/L$ be a hypersurface of degree at most its ambient projective
dimension. The hypersurface exact sequence gives $\chi(T,\OO_T)=1$.
By the same support filtration choose an integral closed support
$T_0\subset T$ of minimal dimension with
$\ell\nmid\chi(T_0,\OO_{T_0})$. For a projective birational
modification $T'\to T_0$, the alternating direct image of $\OO_{T'}$
differs from $\OO_{T_0}$ only on smaller supports. Thus
$\chi(T',\OO_{T'})$ is still prime to $\ell$.

For each projective embedding take the flat closure over the
valuation ring of $L$. Each degree of the homogeneous coordinate
ring formed by contraction of the generic ideal is a finite
torsion-free module over a valuation ring, hence free. The two
fibres have the same Hilbert polynomial, so the special fibre has
Euler characteristic prime to $\ell$. Its index is prime to $\ell$
by the preceding paragraph. Since all finite extensions of $u$
have $\ell$-power degree, the special fibre has a $u$-point.

Include graph closures in products among these models, with their
projections. Any finite set of compatibility conditions on the
residue points can be met by first taking a common dominating graph
closure, projectively embedded via the Segre embedding. By compactness
there are compatible points over an elementary extension $u'\succ u$.
Explicitly, use variables for the projective coordinates of one
point on each special fibre, impose the equations for the points
and their projections and adjoin the elementary diagram of $u$.
Every finite subset has a solution over $u$. At the images of these
points the union of the local rings is a valuation ring of $L(T_0)$,
because graphs of functions to $\PP^1$ decide membership of a
function or its inverse. It dominates the valuation ring of $L$,
and its residue field embeds into $u'$ by the compatible evaluations.

\smallskip
\noindent\emph{Descent to $L$.}
We spell out the passage to a tame extension to apply Kuhlmann's
existential principle \cite[Theorem~1.4]{Kuh}. Starting with this
valuation on $L(T_0)$, adjoin $p$-th roots to make the value group
$p$-divisible and the residue field perfect. For a value outside
$p$ times the group, a $p$-th root of an element of that value uses
the full extension degree in the ramification index, leaving the
residue unchanged. For a unit whose residue is not a $p$-th power,
a $p$-th root uses the full degree in the residue extension. These
claims follow from the fundamental inequality for valuations.
Run through the requirements for the current field, adjoining a
root when still necessary, take unions at limit steps, and repeat
for the resulting fields. In the union the residue field still
embeds in the perfect field $u'$. Take a maximal immediate extension
$L'$. It is henselian and algebraically maximal, with $p$-divisible
value group and perfect residue, hence tame
\cite[Theorem~3.2]{Kuh}.

The residue of $L$ is existentially closed in that of $L'$ since
the latter embeds in $u'$ over $u$. The nonzero divisible ordered
value group of $L$ is existentially closed in that of $L'$ by
embedding the latter in its divisible hull and using quantifier
elimination for divisible ordered abelian groups. The cited
existential principle for tame fields now gives $L\prec_{\exists}L'$.
The generic point of $T_0$ gives an $L'$-point of $T$, so a
nontrivial zero exists over $L$. This proves the $C_1$ assertion.
\end{proof}

\begin{lemma}\label{lem:constants}
One has $k^\times\subset N_1(X/F)$. Likewise, for a smooth degree
$d$ hypersurface in $\PP^n$ over $k_0((s))$ with $n\ge d^2$ and
$k_0$ a $p$-adic field, the point norms contain $k_0^\times$.
\end{lemma}

\begin{proof}
Use $k_0=k$ in the curve case. If the quotient of the constants by
their intersection with the point norm group is nonzero, it has a
nonzero character of prime order $\ell$, continuous since
$k_0^{\times d}$ is open of finite index and \eqref{eq:exponent}
holds. By local reciprocity view it as a Galois character. Choose
$L$ by Lemma~\ref{lem:characterfield}. It has an extension of
degree $\ell$. For the curve, Lemma~\ref{lem:systems} gives a point
over $L(C)$, descending to $k_1(C)$ for some finite $k_1/k$ in $L$.

For the Laurent assertion make the equation integral. On each
chart obtained by setting one coordinate to one let $g$ be its
equation. Smoothness over $k_0((s))$ and the Nullstellensatz give
the unit ideal there for $g$ and its partials. Clear denominators
and take a common $N\ge0$ on the finitely many charts, so that
\[
 s^N\in(g,\partial_1g,\ldots,\partial_ng)
       \quad\text{in }k_0[[s]][X_1,\ldots,X_n].
\]
Choose $c>2N$ and $h=dc$. For a polynomial vector of degree at most
$h$ over $L$, vanishing modulo $s^{dh+c}$ imposes at most $dh+c$
forms of degree $d$ on $(n+1)(h+1)>d(dh+c)$ coefficients.
Lemma~\ref{lem:systems} gives a nonzero vector, already defined
over some finite $k_1/k_0$ inside $L$. Divide out the common
power $s^j$, $j\le h$, then normalize a unit coordinate to one
in $k_1[[s]]$. Homogeneity leaves error order at least
$dh+c-dj\ge c$. The identity forces some partial to have order
at most $N$, so Hensel's lemma in that variable yields a point
over $k_1((s))$.

In both cases norms of constants from the resulting point field
are the ordinary norms from $k_1/k_0$, by geometric integrality in
the curve case and the coefficient extension in the Laurent case.
The character therefore vanishes on these norms. Compatibility of
local reciprocity with norms means that its Galois restriction to
$k_1$ is zero, contradicting its nonzero restriction to $L$.
\end{proof}

\subsection{The local norm quotients}

\begin{proposition}\label{prop:hor}
The order at $P$ identifies
$D(X_{F_P^{\mathrm{hor}}}/F_P^{\mathrm{hor}})$ with $\Z/h_P\Z$.
In particular
\begin{equation}\label{eq:kernel}
 B\simeq\ker\left(D(X/F)\longrightarrow
      \prod_{P\in C^{(1)}}D(X_{F_P^{\mathrm{hor}}}/F_P^{\mathrm{hor}})\right).
\end{equation}
\end{proposition}

\begin{proof}
Choose a uniformizer $s$ and identify
$F_P^{\mathrm{hor}}=k(P)((s))$. The residue characteristic for
this valuation is zero. Principal units are $d$-divisible, and
constant units are point norms by Lemma~\ref{lem:constants}. In a
finite point field properness gives a specialization to $Y_P$ over
the residue extension. The order of a norm is the residue degree
times the upstairs order, hence is divisible by $h_P$.

Conversely let $y\in Y_P$ be a closed point with residue $E$. In
the completed local ring at $y$, regularity and the separability of
the coefficient extensions give coordinates
$E[[x_1,\ldots,x_{\dim Y}]]$ compatible with $k(P)$. The image of
$s$ is a nonzero series with zero constant term. As $E$ is infinite,
choose a line $x_i=c_i t$ avoiding the zero set of its first nonzero
homogeneous part. This defines an arc on which $s$ has finite
positive order. It induces a finite extension
$k(P)((s))\subset E((t))$ with residue $E$, by power series division
over $E$ and finiteness of $E/k(P)$. The generic point of the arc
gives a point of $X$ in that field. The norm of $t$ has order
$[E:k(P)]$. Taking all $y$ proves the local assertion. Now use
\eqref{eq:horizontal} and the first assertion of
Lemma~\ref{lem:constants}.
\end{proof}

\section{The horizontal kernel on an alteration}\label{sec:alteration}

The first question is how much torsion reduction might hide.
For any $m>0$, right exactness applied to \eqref{eq:AJB} gives
\begin{equation}\label{eq:modkernel}
 \ker(A/mA\longrightarrow J/mJ)=B/(B\cap mA).
\end{equation}
Fix a prime $\ell\mid d$ with $\ell\ne p$. Write $H'\{\ell\}$
for the $\ell$-primary torsion of an abelian group $H'$. Take
\begin{equation}\label{eq:level}
 e=v_\ell(d),\quad c\ge0\text{ with }\ell^c\Pic(C)\{\ell\}=0,
 \quad m=\ell^{e+c},\quad \Lambda=\Z/m\Z .
\end{equation}
Such a $c$ exists since torsion classes have degree zero and the
degree-zero subgroup embeds in the $k$-points of the Jacobian,
which have an open pro-$p$ subgroup of finite index.

Since $dB=0$, all primary summands away from $\ell$ belong to $mB$.
Conversely if $z=my\in B$ with $y\in A$, the image of $y$ in $J$
is killed by $m$, hence by $\ell^c$. Thus $\ell^c y\in B$ and
$z=\ell^e(\ell^c y)$ has zero $\ell$-primary projection.
Consequently inclusion induces a natural isomorphism
\[
       B\{\ell\}\xrightarrow{\ \sim\ }B/(B\cap mA).
\]

\begin{remark}\label{rem:level}
Reduction $\Z/\ell^2\Z\to\Z/\ell\Z$ becomes an isomorphism
modulo $\ell$, losing its kernel. Conversely, the inclusion
$2\Z\to\Z$ becomes zero modulo two. These examples explain the
torsion allowance in \eqref{eq:level} and the risk of enlarging
$J$ to $\Pic(C)$ before reduction in \eqref{eq:modkernel}.
\end{remark}

\subsection{Cycle representatives on an alteration}

Put $r=\dim Y$. All cohomology groups are étale and $\Lambda(j)$
denotes the $j$-th Tate twist.

We use a proper generically finite morphism $q:Z\to Y$ of degree
$N$ prime to $\ell$, where $Z$ is smooth, projective and integral
over $k$ and admits a regular flat projective $R$-model $\cM$ whose
reduced special fibre $W=(\cM_{\resf})_{\red}$ is a divisor with
strict normal crossings. If $Y$ itself admits such a model we may take $q$
to be the identity. In general we take the flat closure in projective
space and apply Gabber's prime-to-$\ell$ alteration theorem in the
form given by Illusie and Temkin
\cite[Expos\'e~X, 3.3.3, Remark~3.3.4(ii) and Theorem~3.5(ii)]{IT}.
Here the base is excellent of dimension one, the integral flat
model is dominant and the boundary is its closed fibre. The theorem
gives a projective alteration with regular source and strict normal
crossings boundary containing the inverse image of the closed fibre
as a union of components. If necessary, we pass to a dominating
integral component of degree prime to $\ell$. It is flat over $R$,
and its generic fibre is smooth by regularity and characteristic
zero. Since the map to the original model is itself a prime-to-$\ell$
alteration, the degree $N$ includes the full contribution of any
change of base trait.

To compute $A/mA$ we first pass from cycles on $\cM$ to $Z$. Put
\[
 \begin{aligned}
 H&=H^{2r}(W,\Lambda(r)),\\
 Q&=H/\langle\cl_{\cM}(\Gamma)|_W:
             \Gamma\text{ an integral curve in }W\rangle .
 \end{aligned}
\]
Here a curve in $W$ is vertical for $\cM\to\Spec R$, whereas the
definition of $V$ refers to the fibres of $\pi:Y\to C$.
The model is quasi-semistable projective in the terminology of
Saito and Sato \cite[Definition~1.15]{SS}. Their cycle isomorphism
takes values in $H_2(\cM,\Lambda)$. Duality on the regular model
\cite[Lemma~1.8 and Theorem~1.16]{SS} and proper base change give
\begin{equation}\label{eq:SS}
 \CH_1(\cM)/m
 \xrightarrow{\ \sim\ } H^{2r}(\cM,\Lambda(r))
 \xrightarrow{\ \sim\ } H .
\end{equation}
Indeed, the coefficient prime is invertible on $\cM$ and the base
is an excellent henselian discrete valuation ring with finite
residue field. The localization sequence
$\CH_1(W)\to\CH_1(\cM)\to\CH_0(Z)\to0$ remains right exact modulo
$m$. We thus obtain the following identification and projector
\begin{equation}\label{eq:Q}
         Q\simeq\CH_0(Z)/m,\qquad
         P_q=N^{-1}q^*q_*\in\operatorname{End}(Q).
\end{equation}
The maps defining $P_q$ are taken on the smooth generic fibres,
with Chow pullback between smooth varieties \cite{Fulton}. By the
projection formula $q_*q^*=N$, so $P_q$ is idempotent with image
$q^*(\CH_0(Y)/m)$. Finiteness of the Chow groups of zero-cycles modulo
$m$ on both generic fibres follows from \eqref{eq:SS}, finiteness
of cohomology over finite fields and this splitting.

\begin{theorem}\label{thm:finite}
Let $V_m$ be the image of $V$ in $\CH_0(Y)/m$. For any alteration
as above there is a natural isomorphism
\begin{equation}\label{eq:test}
 B\{\ell\}\ \simeq\
 \ker\left(\frac{P_q Q}{q^*V_m}
        \xrightarrow{\ N^{-1}\pi_*q_*\ } J/mJ\right).
\end{equation}
In view of \eqref{eq:kernel} this is the $\ell$-primary obstruction
to horizontal injectivity for $X$.
\end{theorem}

\begin{proof}
By \eqref{eq:Q}, $q^*$ identifies $A/mA$ with $P_q Q/q^*V_m$,
with inverse induced by $N^{-1}q_*$. The map in \eqref{eq:test}
therefore identifies with the map in \eqref{eq:modkernel}, whose
kernel we identified with $B\{\ell\}$.
\end{proof}

This gives a finite group test once the cycle images and maps are
known. It gives no procedure for finding all vertical curve classes
on an arbitrary model.

\section{Intersections and a vanishing criterion}\label{sec:crossings}

Under the hypotheses of Theorem~\ref{thm:crossings}, subtracting
vertical curves and using duality will kill all component restrictions.
We must also account for double intersections.

\subsection{Cohomology of the components and their intersections}

We write $\cM_{\resf}=\sum_i n_i W_i$ as a divisor, where the $W_i$
are the irreducible components of $W$, and put $W_{ij}=W_i\cap W_j$.
The contribution of the double intersections is measured by the
cokernel of the map
\[
 \delta:\bigoplus_i H^{2r-1}(W_i,\Lambda(r))
       \longrightarrow
       \bigoplus_{i<j} H^{2r-1}(W_{ij},\Lambda(r))
\]
given by alternating restriction.

\begin{lemma}\label{lem:intersections}
There is a natural exact sequence
\begin{equation}\label{eq:intersections}
 0\longrightarrow\coker\delta\longrightarrow H
  \longrightarrow\bigoplus_i H^{2r}(W_i,\Lambda(r))
  \longrightarrow0 .
\end{equation}
Each summand at the right pairs perfectly with $H^1(W_i,\Lambda)$.
For each connected component $D$ of a double intersection let
$k_D$ be its full finite field of constants. The corresponding
summand of the target of $\delta$ is canonically
\begin{equation}\label{eq:twist}
 H^{2r-1}(D,\Lambda(r))\simeq H^1(k_D,\Lambda(1))
                   \simeq k_D^\times/k_D^{\times m}.
\end{equation}
\end{lemma}

\begin{proof}
Use the resolution of the constant sheaf by the alternating complex
on intersections of distinct components. On a geometric stalk it is
the augmented cochain complex of a simplex. In the associated
spectral sequence column $a$ consists of cohomology of intersections
of $a+1$ components. These are smooth projective of dimension $r-a$
when nonempty, so rows above $2(r-a)+1$ vanish over the finite
field. In total degree $2r$ only columns zero and one remain. The
first differential into column one in that degree is $\delta$.
A differential of length $s\ge2$ out of $(0,2r)$ would land in
row $2r-s+1>2(r-s)+1$. The same bound excludes higher differentials
out of $(1,2r-1)$, and none can enter these positions. This gives
\eqref{eq:intersections}.

Poincaré duality and duality over a finite field
\cite{Milne} give the asserted pairings, with values in $\Lambda$
via the trace in top degree. For a closed point $x$ the projection
formula moves the character across the Gysin map of $x$. By
transitivity of trace the pairing is then the trace of the restricted
character over $\kappa(x)$, namely its value on arithmetic Frobenius.
This calculation works in every component dimension. For the
class field theory of arithmetic surfaces see Kato and Saito
\cite{KS}.
For a double component $D$, use Hochschild--Serre over $k_D$.
Only $H^1$ of the top geometric cohomology contributes in degree
$2r-1$. The dimension of $D$ is $r-1$, so geometric trace leaves
one Tate twist, giving \eqref{eq:twist} by Kummer theory.
\end{proof}

\subsection{Intersection degrees and the incidence graph}

We denote the set of components by $I$ and assume that the $W_i$
are geometrically integral over $\resf$, that the incidence graph
is connected and that every $n_i$ is prime to $\ell$. The graph has
one edge for each connected component $D$ of a double intersection
$W_{ij}$. Orient the edges arbitrarily and use tail minus head
for $\delta$ on each edge. On $H^{2r}(W_i,\Lambda(r))$ degree
means pairing with the constant character sending Frobenius to
one. This gives ordinary degree modulo $m$ on zero-cycles by
Lemma~\ref{lem:intersections}.

To a curve $\Gamma\subset W_i$ we associate a column $S(\Gamma)$
indexed by the edges. For an edge $D$ incident to $i$, its entry
is the intersection degree $(\Gamma\cdot D)_{W_i}$ over $\resf$,
taken with positive sign at the tail and negative sign at the
head. The other entries are zero. We use Cartier intersection with
$D$, even when the curve is contained in $D$. The columns define
a homomorphism $S$ on the direct sum of the groups of integral
one-cycles on the components.

\begin{lemma}\label{lem:degrees}
If $S$ is surjective modulo $\ell$, vertical curves give all degree
vectors $(d_i)\in\Lambda^I$ with $\sum_i n_i d_i=0$ under
\eqref{eq:SS} and restriction to the $W_i$. Moreover $\delta$ is
surjective if, in addition, each restriction
\begin{equation}\label{eq:constedge}
           H^1(\resf,\Lambda(1))\longrightarrow H^1(k_D,\Lambda(1))
\end{equation}
is surjective. In particular this last hypothesis holds when every
edge divisor is geometrically connected.
\end{lemma}

\begin{proof}
Choose finitely many columns with a full-rank minor modulo $\ell$.
It remains a unit modulo $m$, so $S$ is onto over $\Lambda$.

\emph{Weighted degrees.}
For a vertical curve $\Gamma\subset W_i$ the degrees on components
$j\ne i$ are the sums of the intersection degrees with the $D$
joining $i$ and $j$. Its degree at $i$ is determined by the relation
$\sum_j n_j d_j=0$ since the total special fibre is principal.
These formulas follow by Cartier restriction and self-intersection.
In cohomology, write the class of $\Gamma$ on $\cM$ as the Gysin
image of its class on $W_i$. Restricting back to $W_i$ cups with
the first Chern class of the normal bundle, and restricting to
$W_j$ uses the transverse intersection $W_{ij}$ and its Gysin map.

Let $\partial$ be the incidence boundary sending an oriented edge
to its head minus its tail. Multiply the degree rows by $n_j$.
For a curve on $W_i$ the resulting column is
\[
               \partial\,\operatorname{diag}_{D\subset W_a\cap W_b}
                  (n_a n_b)\, S(\Gamma)/n_i .
\]
The row, edge and column scalings are units. The image of $\partial$
for a connected graph is the vectors with sum zero, as is seen by
using paths to a fixed vertex. This proves the first assertion.

\emph{Twisted restrictions.} Put $H_0=H^1(\resf,\Lambda(1))$. A curve
class on $W_i$ has degree $2r-2$ and twist $r-1$. Cup it with the
pullback of $u\in H_0$ to obtain an element of the source of $\delta$.
With the same choice of signs, its component at $D$ under
\eqref{eq:twist} is
\begin{equation}\label{eq:edgecolumn}
            \frac{S(\Gamma)_D}{[k_D:\resf]}\,
                  \operatorname{res}_{k_D/\resf}(u) .
\end{equation}
Indeed the trace over $k_D$ uses the degree over $k_D$ of the
intersection cycle, by the projection formula. The integer
$[k_D:\resf]$ divides every entry in row $D$ of $S$, so surjectivity
modulo $\ell$ makes it a unit in $\Lambda$. Tensor the surjection
given by $S$ over $\Lambda$ with $H_0$, apply these invertible row
scalings and then the componentwise surjections \eqref{eq:constedge}.
Equation~\eqref{eq:edgecolumn} gives surjectivity of $\delta$.
\end{proof}

\begin{remark}\label{rem:twist}
The trace groups in \eqref{eq:twist} need not be copies of $\Lambda$.
For example at $m=3$ the restriction from $\F_2$ to $\F_4$ on
$H^1(-,\Lambda(1))$ has zero source and target of order three,
although the extension has degree prime to three. Thus the degree
matrix alone does not justify the last step of the proof for
arbitrary fields of constants. One can test $\delta$ directly, or
keep its cokernel in the calculation below.
\end{remark}

\subsection{Characters pulled back from the curve}

\begin{lemma}\label{lem:pullback}
The morphism $\pi$ induces an isomorphism
\begin{equation}\label{eq:Hone}
              \pi^*:H^1(C,\Lambda)\xrightarrow{\ \sim\ }H^1(Y,\Lambda).
\end{equation}
\end{lemma}

\begin{proof}
Over $\bar k$ the generic fibre has a rational point over
$\bar k(C)$ by Tsen's theorem, since $n\ge d$. Properness extends
it to a section over $\bar C$. The geometric generic hypersurface
has zero $H^1$ by weak Lefschetz, since $n-1\ge3$. Hence on the
generic fibre every $H^1$ class comes from $\bar k(C)$ by
Hochschild--Serre. For a class on $\bar Y$, pull back along the
section to obtain this same class on the base. Subtracting its
pullback to $\bar Y$ gives zero on the generic fibre and therefore
on the function field. Restriction to the function field is injective
in degree one for a normal integral scheme, so the difference
vanishes. This proves the geometric isomorphism, injectivity also
following from the section. In the two low-degree Hochschild--Serre
sequences the maps on $H^1(k,\Lambda)$ and $H^2(k,\Lambda)$ are the
identity and the map on invariant geometric $H^1$ is an isomorphism.
Exactness gives \eqref{eq:Hone} over $k$.
\end{proof}

\subsection{The weighted pairing}

For a character on the special fibre we weight the component
pairings by the multiplicities. On the closure of a zero-cycle
the resulting sum is a cup product on the generic fibre.

For $\eta\in H^1(W,\Lambda)$ we denote by $\tilde\eta$ its unique
lift to $\cM$ under proper base change and by $\eta_Z$ the
restriction of this lift to $Z$. For $\xi\in H$ we write $\xi_i$
for its restriction to $W_i$ and put
\[
        [\xi,\eta]_W=\sum_i n_i\,
            \langle\xi_i,\eta|_{W_i}\rangle_{W_i}\in\Lambda,
\]
where the summands use the trace pairings of
Lemma~\ref{lem:intersections}. We normalize the local invariant
on $m$-torsion to take values in $\Lambda$ by sending $1/m$ to
$1$ and use arithmetic Frobenius in the unramified character
formula. We write $(\varpi)$ for the Kummer class of the base
uniformizer.

\begin{lemma}\label{lem:pair}
Vertical curve classes pair to zero with every $\eta$. On the
closure $\bar z'$ of a zero-cycle $z'$ on $Z$ one has
\begin{equation}\label{eq:weightedpair}
 [\cl_{\cM}(\bar z')|_W,\eta]_W
             =\inv_k\bigl((\eta_Z\cup(\varpi))(z')\bigr).
\end{equation}
For $z'=q^*z$ with $\pi_*z=0$ in $\Pic(C)$ the right side vanishes.
\end{lemma}

\begin{proof}
For a vertical curve use the projection formula for its intersections
with the $W_i$ and the common character $\tilde\eta$. Their weighted
sum on the curve is intersection with the principal divisor of
$\varpi$, hence zero.

Let a closed point of $Z$ with field $E$ specialize to $x\in W$.
Its closure is integral, proper and quasi-finite over $R$, with
normalization $\Spec\OO_E$. Write $\kappa_E$ for the residue field
of $E$ and $f_x=[\kappa_E:\kappa(x)]$. On the normalization let
$a_i$ be the order of a local equation of $W_i$, taking $a_i=0$
if $x\notin W_i$. Pulling back the divisor of $\varpi$ gives
\[
                    \sum_i n_i a_i=e(E/k).
\]
The restriction of the closure class to $W_i$ is the class of
the Cartier intersection \cite[Proposition~9.1]{SS}. Computing it on
the normalization and pushing down gives $f_x a_i[x]$. The pullback
of $\tilde\eta$ to $\OO_E$ is unramified. Write $\eta_x$ and
$\eta_E$ for the characters on
$\kappa(x)$ and $\kappa_E$, respectively. Since arithmetic Frobenius
over $\kappa_E$ restricts to the $f_x$-th power of Frobenius at $x$,
the weighted pairing is
\[
\begin{aligned}
 \sum_i n_i f_x a_i\,\eta_x(\mathrm{Frob}_x)
     &= e(E/k)\,\eta_E(\mathrm{Frob}_{\kappa_E})\\
     &= \inv_E\bigl(\eta_Z|_E\cup(\varpi)|_E\bigr).
\end{aligned}
\]
The second equality is the unramified character formula. Thus the
residue degree occurs exactly once. Compatibility of invariant and
corestriction gives
\eqref{eq:weightedpair} by linearity. In particular ignoring the
multiplicities of the total fibre would lose the ramification factor.

For the last assertion, proper cohomological pushforward between the
smooth projective generic fibres of equal dimension gives
\[
 q_*(\eta_Z\cup(\varpi))=(q_*\eta_Z)\cup(\varpi)
                         \quad\text{in } H^2(Y,\Lambda(1)).
\]
The projection formula for cycle classes computes the evaluation
on $q^*z$ as evaluation of this class on $z$. By
Lemma~\ref{lem:pullback}, $q_*\eta_Z=\pi^*\eta_C$ for some
$\eta_C$ on $C$. Evaluation
of $\pi^*(\eta_C\cup(\varpi))$ on $z$ factors through $\pi_*z$
in $\CH_0(C)=\Pic(C)$ and is zero under the stated hypothesis.
\end{proof}

\subsection{A vanishing criterion for a special fibre with crossings}

The weighted pairing factors through restriction to the components.
We must therefore account separately for classes coming from the
double intersections. We denote by $Q_{\mathrm{int}}$ the image of
$\coker\delta$ in $Q$ under \eqref{eq:intersections} and \eqref{eq:Q}.

\begin{theorem}\label{thm:crossings}
Assume that all components $W_i$ are geometrically integral over
$\resf$, the incidence graph is connected and every $n_i$ is a unit
modulo $\ell$. Suppose the following conditions hold.
\begin{enumerate}
\item The signed intersection map $S$ is onto modulo $\ell$.
\item For some $W_0$ the restriction
$H^1(W,\Lambda)\to H^1(W_0,\Lambda)$ is onto. For $i\ne0$ every
element of $H^1(W_i,\Lambda)$ is a constant character, meaning one
pulled back from $\resf$.
\item $P_q Q_{\mathrm{int}}\subset q^*V_m$. This is automatic if
$\delta$ is onto, in particular under \textup{(i)} and
\eqref{eq:constedge}.
\end{enumerate}
Then $B\{\ell\}=0$.
\end{theorem}

\begin{proof}
Take $\gamma\in B\{\ell\}$ and represent it by a zero-cycle $z$ on
$Y$ with $\pi_*z=0$ in $\Pic(C)$. Let $\xi\in H$ be the class of
the closure of a representative of $q^*z$. By
Lemma~\ref{lem:pair} it is orthogonal to every character on $W$.
In particular the constant character sending Frobenius to one
gives $\sum_i n_i\deg\xi_i=0$. By (i) and
Lemma~\ref{lem:degrees} subtract vertical curve classes to get
$\xi'$ of degree zero on every component. Its image in $Q$ and
its pairings are unchanged.

For $i\ne0$ the component $\xi'_i$ pairs trivially with every
character because its degree is zero and all characters are constant.
For $i=0$ use the surjectivity in (ii) and invertibility of $n_0$ in
the weighted pairing to reach the same conclusion. Perfect duality
gives $\xi'_i=0$ for all $i$. Now \eqref{eq:intersections} places
$\xi'$ in the image of $\coker\delta$. Its class in $Q$ is
$q^*z\bmod m$, already fixed by $P_q$, so it lies in
$P_qQ_{\mathrm{int}}\subset q^*V_m$ by (iii). The image of
$\gamma$ in \eqref{eq:test} is zero, hence $\gamma=0$.
\end{proof}

\begin{example}\label{ex:tree}
Take a reduced tree of smooth geometrically integral components
with geometrically connected double divisors and no triple
intersections. Suppose the components other than $W_0$ and all
double divisors have only constant $H^1$ at these coefficients.
For each edge assume there is a curve on one side meeting the edge
with degree prime to $\ell$ and missing the other edges on that
side. These columns give (i). A character on $W_0$ extends along
the tree by using a constant character on each successive component
matching its restriction to the preceding double divisor. The
alternating resolution in degree one lifts this compatible tuple to
$W$, giving (ii). Condition (iii) follows from
Lemma~\ref{lem:degrees}. A single smooth geometrically integral
component of multiplicity one is the good reduction case.
\end{example}

Connectivity alone does not suffice to control the intersection
degrees. For instance, a column $(\ell,-\ell)$ vanishes
modulo $\ell$. Nor can one in general identify the whole group
$H$ for a singular union with the dual of $H^1(W,\Lambda)$.
For two projective lines over a finite field meeting in a rational
point, the resolution by components gives
$H^2(W,\Lambda(1))\simeq\Lambda^2$ and $H^1(W,\Lambda)\simeq\Lambda$.
In higher dimensions \eqref{eq:intersections} exhibits a further
possible contribution from the double intersections.

The alteration theorem gives a regular model whose boundary has
strict normal crossings. It does not ensure the additional
hypotheses of Theorem~\ref{thm:crossings}. Whether the map in
\eqref{eq:test} is always injective remains open here. The use of
invertible coefficients in \eqref{eq:SS} also leaves the general
$p$-primary problem outside this calculation.

\appendix
\section{Finite checks}\label{sec:checks}

The accompanying program \texttt{verify.py} tests finite cases of
the arguments above using integer arithmetic, rational comparisons
and calculations in finite fields. It requires only the Python
standard library.

\begin{enumerate}
\item For each of the $512$ subsets of $\F_3^2$, the program first
takes the quotient of the group of edge symbols by the
single-direction relations of Lemma~\ref{lem:plane}. It compares the
rank of the triangle relations with the dimension of the kernel
of the map sending the remaining symbols to their differences.
For the $432$ ordered noncollinear triples the program reuses
$24$ regular subdivisions. It checks \eqref{eq:bend}, dominance
on the intervening rays and the mixed bounds on the three designated
rays for selected lifts. It compares scalar corrections and
individual orders in both directions and for both signs. A separate
example in characteristic two finds the order of a residue zero
and tests the rational identity at sample values, retaining the
higher-order term in the correction.

\item The program tests the graded dimension bounds for cyclic
value groups. In characteristic three it tests the separation of
cube supports for polynomials of degree at most one.
It computes norms by determinants, including the sign in quotients
with repeated roots, and tests the differential of the norm in
degrees two and three. The examples of a narrow interval in
Section~\ref{sec:change} and of failure of the quartic filtration
in Section~\ref{sec:limits} serve as negative controls.

\item In the dyadic case there are $38$ partitions of seventeen
into parts of size at most four with at most four singletons.
The program enumerates these partitions and tests the block
counts. It also tests the binary quartic of
Corollary~\ref{cor:quartic} over fields of orders $2,4,8,16$,
including smooth zeros obtained by cancellation between weighted
blocks.

\item Finite abelian groups provide tests of the horizontal
sequence, the coefficient level in \eqref{eq:level} and the
projector associated with the alteration. For a path the columns
have weighted degree zero by construction. The program checks
their rank and, for paths on three vertices, compares their span
with the full kernel modulo $4,5,8,9$. A quadratic example compares
the length at a rational centre with the size of a Frobenius orbit
on the normalization. The remaining lattice, sign and integer
identities are auxiliary checks.
\end{enumerate}

The total of $74551$ checks in $79$ groups includes repeated
specializations. These calculations neither construct the required
curves on a general model nor establish the cohomological
comparisons. The existence of points, weak approximation and
patching over infinite fields rest on the proofs and theorems
cited above.

\section*{AI Disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}